\documentclass[12pt,reqno]{amsart}

\usepackage{amssymb}
\usepackage{mathrsfs}
\usepackage[english]{babel}
\usepackage[margin=1.25in,footskip=0.3in,headheight=14pt]{geometry}
\usepackage{hyperref}
\hypersetup{pdftitle={The Refined Conifold Gap for Local P2},pdfauthor={Xin Wang}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\PP}{\mathbb P}
\newcommand{\CC}{\mathbb C}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\Mbar}{\overline{\mathcal M}}
\newcommand{\GW}{\mathsf{GW}}
\newcommand{\cf}{\mathrm{cf}}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Disc}{Disc}
\DeclareMathOperator{\ch}{ch}

\begin{document}
\title[The refined conifold gap for local \(\PP^2\)]
      {The Refined Conifold Gap for Local \(\PP^2\)}
\author[X.~Wang]{Xin Wang}
\address{School of Mathematics, Shandong University, Jinan, Shandong 250100, China}
\email{wangxin2015@sdu.edu.cn}
\date{}
\begin{abstract}
We prove the conifold gap for the connected, unmarked, positive-degree
refined Gromov--Witten potentials of local \(\PP^2\).
For independent formal equivariant weights \(a,b\) and total genus \(g\ge2\),
the entire polar part in the conifold polarization is
\(\beta_{2g-2}(a,b)T^{2-2g}\), where \(T\) is the rescaled vanishing
period and \(\beta_{2g-2}\) is the Barnes double Gamma coefficient.
The remainder is holomorphic in every refined sector, including those
with both refinement indices positive. At infinitely many weight
ratios, we cut the stable graphs and express their potentially singular
contributions in terms of cubic Hodge potentials. Order bounds and
an integer-time vanishing theorem leave the time-constant term as
the only possible source of poles. An exact period identity and the
cubic Hodge coefficient formula identify its contribution with the
Barnes term. Polynomial interpolation gives the result for
independent weights.
\end{abstract}


\maketitle
\tableofcontents
\allowdisplaybreaks

\section{Introduction}\label{sec:introduction}

At the conifold of the mirror of local \(\PP^2\), Brini and Schuler
computed the leading pole of the refined Gromov--Witten potentials
in total genus \(g\ge2\) and conjectured that it is the entire polar part
\cite[Theorem~6.11 and Remark~6.12]{BS}.
We prove their conjecture for the positive-degree potentials with two
independent equivariant parameters. Theorem~\ref{thm:gap} gives holomorphy after subtraction of the
Barnes double Gamma term in each refined sector, including those with
both refinement indices positive.

\subsection{Refined Gromov--Witten potentials of local \texorpdfstring{\(\PP^2\)}{P2}}

For the local projective plane \(\operatorname{Tot}(K_{\PP^2})\),
we use the refined target and fiber torus of Brini and Schuler
\cite[equation~(4.1)]{BS}.
\[
 Z=\operatorname{Tot}(K_{\PP^2}\oplus\mathcal O_{\PP^2}^{\oplus2}),
 \qquad \mathsf T_{\mathrm F}=(\CC^\times)^2.
\]
The torus fixes the base, and \(a,b\) are the equivariant first Chern
classes of its coordinate characters. The three summands have weights
\(a+b,-a,-b\), whose sum is zero, so the action preserves the
holomorphic volume form.

For \(d>0\), let \(\Mbar_{g,0}(\PP^2,d)\) be the stack of degree-\(d\)
stable maps from connected unmarked curves of genus \(g\), with
universal curve \(\pi\colon\mathcal C\to\Mbar_{g,0}(\PP^2,d)\) and map
\(f\colon\mathcal C\to\PP^2\) \cite{BM}. Projection to \(\PP^2\)
preserves stability because any complete component mapping into
an affine fiber is contracted. Since \(f^*K_{\PP^2}\) has negative degree on each positive-degree
component, every section vanishes there. By connectedness, it also
vanishes on all degree-zero components, so \(R^0\pi_*f^*K_{\PP^2}=0\). Sections of the two trivial summands
are constant on the domain, so their nonzero weights force them to
vanish on every fixed map. Thus the fixed stack in \(Z\) is
\(\Mbar_{g,0}(\PP^2,d)\).

We use \(\mathcal Q\) for the degree variable,
\(\mathbb E=\pi_*\omega_\pi\) for the Hodge bundle, \(\CC_w\)
for the one-dimensional representation of weight \(w\), and
\(e_{\mathsf T_{\mathrm F}}\) for the equivariant Euler class.
For a trivial direction of weight
\(w\), relative Serre duality gives the inverse Euler factor
\(e_{\mathsf T_{\mathrm F}}(\mathbb E^\vee\otimes\CC_w)/w\).
Using \(w=-a,-b\) and the canonical-bundle direction of weight
\(a+b\), virtual localization \cite[equation~(1)]{GP} gives the
positive-degree potential for \(ab(a+b)\ne0\). The integral uses the
stable-map virtual fundamental class \cite[Theorem~6]{BehrendGW}.
\begin{equation}\label{eq:refined-localization}
 \begin{aligned}
  \GW_g(a,b;\mathcal Q)
  &=\frac{1}{ab}\sum_{d>0}\mathcal Q^d
    \int_{[\Mbar_{g,0}(\PP^2,d)]^{\mathrm{vir}}}
    e_{\mathsf T_{\mathrm F}}\bigl(R^1\pi_*f^*K_{\PP^2}\bigr)\\
  &\qquad{}\times
    e_{\mathsf T_{\mathrm F}}(\mathbb E^\vee\otimes\CC_{-a})\,
    e_{\mathsf T_{\mathrm F}}(\mathbb E^\vee\otimes\CC_{-b}).
 \end{aligned}
\end{equation}

The coefficients of \(ab\GW_g\) are symmetric polynomials in
\(a,b\), since the canonical-bundle factor depends on \(a+b\)
and swapping \(a,b\) exchanges the Hodge factors. The
Riemann--Roch formula gives rank \(3d+g-1\) for
\(R^1\pi_*f^*K_{\PP^2}\), which equals the virtual dimension.
The Hodge bundle has rank \(g\), so the integration leaves degree
\(2g\) in the weights. Each monomial
\((a+b)^i(ab)^j\) in this degree has \(i=2n\) and \(j=g-n\).
Thus the symmetric polynomial expansion gives
\[
 \GW_g(a,b;\mathcal Q)
 =\sum_{n+h=g}(a+b)^{2n}(ab)^{h-1}F^{(n,h)}(\mathcal Q).
\]
The indices \(n,h\) are nonnegative, with total genus \(g=n+h\).
We call the coefficient series \(F^{(n,h)}\) the \emph{refined sectors},
with \(n,h>0\) in the mixed sectors.

At \(a+b=0\) with \(ab\ne0\), the canonical-bundle Euler class
in \eqref{eq:refined-localization} has ordinary Chow codimension
\(3d+g-1\), the full virtual dimension. Thus only the
Chow degree-zero parts \((-a)^g\) and \((-b)^g\) of the Hodge
Euler classes contribute. Dividing their product by \(ab\) gives
\((ab)^{g-1}\) times the ordinary local potential, since all
positive-degree maps to \(\operatorname{Tot}(K_{\PP^2})\) lie on the
zero section. Hence \(F^{(0,g)}\) is the ordinary local potential.

The specialization at \(b=0\) of \(ab\GW_g\) is \(a^{2g}F^{(g,0)}\).
After division by invertible \(a\), the Nekrasov--Shatashvili limit is
\begin{equation}\label{eq:ns-limit}
 \left.b\GW_g(a,b;\mathcal Q)\right|_{b=0}
   =a^{2g-1}F^{(g,0)}(\mathcal Q).
\end{equation}
For a smooth cubic \(E\subset\PP^2\), the relative integral for
\((\PP^2,E)\) has one contact of order \(3d\) and integrand
\(\lambda_g=c_g(\mathbb E)\). The coefficient of \(\mathcal Q^d\)
in this limit is that integral multiplied by
\((-1)^{3d+1}a^{2g-1}/(3d)\) \cite[Corollary~4.2]{BS}.

\subsection{The conifold gap in every refined sector}

The mirror family of local \(\PP^2\) has a nodal fiber at
\(y=-1/27\). We set \(\xi=1+27y\) and
\(\theta_y=y\,d/dy=(\xi-1)\,d/d\xi\).
The vanishing period \(t\) solves the Picard--Fuchs equation
\cite[equation~(31)]{CKYZ}. The period calculation in
Section~\ref{sec:connection} gives the derivative \(A_{\cf}\) in
the normalization below, where \(T\) is the rescaled period for
the polar part.
\begin{equation}\label{eq:coordinate}
 t|_{\xi=0}=0,\qquad
 A_{\cf}=\theta_y t=-{}_2F_1(1/3,2/3;1;\xi),\qquad
 T=\frac{t}{\sqrt{-3}} .
\end{equation}
In this normalization, \(t=\xi+(11/18)\xi^2+O(\xi^3)\)
\cite[equation~(7.11)]{HKK}.

At large radius the mirror map is \(\mathcal Q=\mathcal Q(y)=y+O(y^2)\).
We use \(A=\theta_y\log\mathcal Q(y)\), the propagator
\(F=\theta_y\log A\), and the inverse discriminant \(X=\xi^{-1}\).
We write \([u^k]\) for the coefficient of \(u^k\) in a Laurent series
at \(u=0\). The Barnes double Gamma coefficient and the conifold
substitution are those of Brini and Schuler
\cite[equation~(6.15) and section~6.3.3]{BS}.
\begin{equation}\label{eq:barnes-coefficient}
 \beta_{2g-2}(a,b)=(2g-3)!\,[u^{2g-2}]
       \frac{1}{4\sinh(au/2)\sinh(bu/2)}
 \qquad(g\ge2).
\end{equation}
The index in \eqref{eq:barnes-coefficient} agrees with their genus-two
calculation. The period \(t\) is their \(t_{\cf}\).
The conifold substitution fixes algebraic coefficients and acts on the
generators by
\begin{equation}\label{eq:conifold-substitution}
 A\longmapsto A_{\cf},\qquad
 F\longmapsto F_{\cf}=\theta_y\log A_{\cf},\qquad
 X\longmapsto X .
\end{equation}
For \(n+h\ge2\), the finite-generation theorem recalled in
Section~\ref{sec:interpolation} gives \(F^{(n,h)}\in\QQ[X^{\pm1},F]\).
Writing \(F_\cf^{(n,h)}\) for its image under
\eqref{eq:conifold-substitution}, we have
\[
 \GW_g^\cf(a,b;t)
 =\sum_{n+h=g}(a+b)^{2n}(ab)^{h-1} F_\cf^{(n,h)}(t).
\]

We take \(a,b\) to be independent formal weights and invert \(ab\).
We write \(\CC\{T\}\) for the ring of holomorphic germs at \(T=0\).

\begin{theorem}\label{thm:gap}
For each integer \(g\ge2\), in the conifold polarization we have
\[
 \GW_g^{\cf}(a,b;t)-\beta_{2g-2}(a,b)T^{2-2g}
 \ \in\ \bigoplus_{n+h=g}(a+b)^{2n}(ab)^{h-1}\CC\{T\}.
\]
\end{theorem}

We prove Theorem~\ref{thm:gap} in Section~\ref{sec:interpolation}.
The weight monomials are linearly independent over \(\CC\{T\}\),
so the remainder in each refined sector is holomorphic.

For example, the expansion \(x/\sinh x=1-x^2/6+7x^4/360+O(x^6)\)
in \eqref{eq:barnes-coefficient} gives
\[
 \beta_2(a,b)
   =\frac{7(a^4+b^4)}{5760ab}+\frac{ab}{576}
   =\frac{7(a+b)^4}{5760ab}
              -\frac{7(a+b)^2}{1440}+\frac{ab}{240}.
\]
Hence the coefficient of \(T^{-2}\) in the genus-two mixed sector
\(F_\cf^{(1,1)}\) is \(-7/1440\).

\subsection{Earlier work on conifold and relative gaps}

For \(g\ge2\), Brini \cite[Corollary~4.4]{BriniGap} and Chang, Guo,
You, and Zhang \cite[section~5.2]{CGYZ} proved the gap for the
positive-degree ordinary potential \(F^{(0,g)}\). Chen, Chen,
Fang, and Zong obtained the ordinary gap from a conifold factorization
including the degree-zero contribution \cite[Corollary~4.4]{CCFZ}.

Bousseau, Fan, Guo, and Wu conjectured the gap for the relative
potential identified with the Nekrasov--Shatashvili limit
in \eqref{eq:ns-limit} \cite[Conjecture~1.9]{BFGW}.
Li proved it for \(g\ge2\) \cite[Theorem~1.1]{LiGap}.

The ordinary and Nekrasov--Shatashvili specializations select
\(F_\cf^{(0,g)}\) and \(F_\cf^{(g,0)}\), respectively.
Theorem~\ref{thm:gap} also gives the gap for \(F_\cf^{(n,h)}\) with
\(n,h>0\).

\subsection{From the quantum connection to the conifold gap}

Only vertices of color \(0\) can contribute poles to the reconstruction
sum. This color corresponds to the unique singular eigenvalue of
quantum multiplication by the hyperplane class. By Lemma~\ref{lem:edges},
a cut flag of color \(0\) and index \(j\) carries a factor \(t^j\)
and a descendant insertion. The Gamma normalization relates the component sum to a cubic Hodge
potential. Each cut flag acts by a derivative on that potential by
Proposition~\ref{prop:component}.

At \(a:b=-N:(N+1)\) for \(N\in\mathbb Z_{>0}\), the derivatives
act on integer times by \eqref{eq:fvh-time}. The factors from the
cut flags and the remaining times give the order bound \(w-(2g'-2)\)
in \eqref{eq:valuation}, where \(g'\) is the component genus and \(w\)
is the weight of the original time monomial. For \(g'\ge2\),
the vanishing theorem \cite[Theorem~1.4]{FVH} and
\eqref{eq:time-coefficients} give regularity of all nonconstant
terms. The order bound also gives regularity for \(g'=0,1\).

A cut-flag derivative annihilates the time-constant term at fixed
spatial variable. A color-\(0\) component without cut flags has no
edge to its complement and hence is the whole connected graph.
By the exact identity \eqref{eq:period}, the sum of the time-constant
contributions of these graphs is proportional to \(t^{2-2g}\).
The formula \eqref{eq:barnes-special} gives its Barnes coefficient.

Finally, finite generation gives meromorphic refined sectors in the
conifold coordinate. After subtracting the Barnes term and multiplying
by \((ab)^{1-g}\), each negative Laurent coefficient is a polynomial
of degree at most \(g\) in \((a+b)^2/(ab)\). Its vanishing at the
distinct values \(-1/[N(N+1)]\) for all \(N\ge1\) gives the gap in
each sector.

\subsection{Organization of the proof and appendices}

This paper is organized as follows.
We compute the conifold quantum connection in Section~\ref{sec:connection},
reconstruct the potential by stable graphs in Section~\ref{sec:graphs},
and prove Theorem~\ref{thm:gap} in Section~\ref{sec:regularity}.
In Appendices~\ref{app:normalization}, \ref{app:graphs}, and
\ref{app:vacuum}, we compute the Gamma normalization, justify the
cotangent-class and automorphism factors, and determine the Barnes
coefficient and low-genus logarithmic terms, respectively.

\section{The quantum connection and the vanishing period}\label{sec:connection}

\subsection{The quantum connection in the conifold coordinate}

For the \(\mathsf T_{\mathrm F}\)-action, let \(H\) be the equivariant
first Chern class of the pullback of \(\mathcal O_{\PP^2}(1)\) with
fiber weight \(-(a+b)/3\). We work in the flat basis
\((\mathbf1,H,H^2)\) of the equivariant cohomology of \(Z\) over
\(\CC(a,b)\), where \(H^2\) is the cup square.
In this basis the equivariant pairing \(\eta\) has Gram matrix
\begin{equation}\label{eq:gram-pairing}
 \bigl(\eta(H^r,H^k)\bigr)_{r,k=0}^2
 =\frac1{3ab}\begin{pmatrix}27/(a+b)^3&0&0\\0&0&-1\\0&-1&a+b\end{pmatrix}.
\end{equation}

Let \(\alpha_0,\alpha_1,\alpha_2\) be the auxiliary weights on the
homogeneous coordinates of \(\PP^2\). The pairing
\eqref{eq:gram-pairing} and the large-radius small quantum product
follow from \cite[equations~(5.3) and~(5.30)]{BS} at the fiberwise
specialization \(\alpha_j=(a+b)/3\). The coefficient of \(\mathbf1\)
in \(H\star H\) is \(\eta(H,H)/\eta(\mathbf1,\mathbf1)=0\).
The substitution \eqref{eq:conifold-substitution} gives the product
in the conifold polarization.
\begin{equation}\label{eq:quantum-square}
 H\star H=\frac{X}{A_\cf^3}H^2+
          \frac{(a+b)X(1-A_\cf^2)}{2A_\cf^3}H .
\end{equation}

Let \(M\) be the dual of conifold quantum multiplication by \(H\),
so \((MC)(\alpha)=C(H\star\alpha)\) for a covector \(C\).
We represent \(C\) by its evaluations on the flat basis. The
inverse Gram matrix gives the pairing
\(\langle C,C'\rangle=C^\top\eta^{-1}C'\), where
\(C^\top\) is the transpose of \(C\). The Frobenius identity makes
\(M\) self-adjoint for this pairing, and the unit gives
\((MC)(\mathbf1)=C(H)\).

At a semisimple point, the primitive idempotents \(e_i\) satisfy
\(e_i\star e_j=\delta_{ij}e_i\) and \(\sum_i e_i=\mathbf1\).
They are pairwise orthogonal for \(\eta\)
\cite[Lemma~3.6]{Dub}. We choose a square root of \(\eta(e_i,e_i)\)
for each \(i\) and use the resulting normalized basis. In the conifold polarization, we write the normalized flat solutions
as \(e^{u_i/z}C_i(z,t)\), with \(z\) the spectral variable.
We obtain the entries \(C_i(z,t)(H^r)\) from the corresponding
normalized large-radius column by \eqref{eq:conifold-substitution}.
The leading covector \(v_i(t)=C_i(0,t)\) is \(\eta\)-dual to the
normalized idempotent. Since \(\mathbf1=\sum_j e_j\) and the idempotents
are orthogonal, \(v_i(t)(\mathbf1)\) is the chosen square root of
\(\eta(e_i,e_i)\). We denote this evaluation by \(\omega_i(t)\).

At large radius, let \(\mathsf S\) be the fundamental solution
satisfying \(zA^{-1}\theta_y\mathsf S(\alpha)=\mathsf S(H\star\alpha)\)
for constant \(\alpha\). The toric mirror theorem
\cite[Theorem~4.2]{GivMirror} identifies the unit column with \(I/z\)
in the mirror coordinate. At distinct auxiliary
weights the resulting identities are
\cite[equations~(5.13)--(5.14) and~(5.37)]{BS}
\begin{equation}\label{eq:mirror-unit}
 \begin{gathered}
  \mathsf S(\mathbf1)=I(y,z)/z,\qquad \mathcal D I=0,\\
  \mathcal D=\prod_{j=0}^2(z\theta_y+\alpha_j)
             +y\prod_{k=0}^2(3z\theta_y+kz).
 \end{gathered}
\end{equation}

Let \(\mathfrak f_i^*\) be dual to the normalized idempotent of the
\(i\)-th coordinate fixed point at \(\mathcal Q=0\), and let \(c_i(z)\)
be the odd exponent determined by the tangent weights in
Appendix~\ref{app:normalization}. The normalized large-radius column is
\begin{equation}\label{eq:flat-normalization}
 e^{u_i/z}C_i^{\mathrm{LR}}(z)(H^r)
 =\mathfrak f_i^*(\mathsf S(H^r))e^{-c_i(z)} .
\end{equation}
By \eqref{eq:mirror-unit}, \(\mathcal D\) annihilates
\(e^{u_i/z}C_i^{\mathrm{LR}}(z)(\mathbf1)\) since \(\mathfrak f_i^*\)
and \(c_i(z)\) are independent of \(y\). Removing the exponential replaces
\(z\theta_y\) by \(z\theta_y+Y_i\), where \(Y_i=\theta_yu_i\).
The leading unit coefficient is nonzero at large radius by the
fixed-point normalization, so the term of order \(z^0\) gives
\begin{equation}\label{eq:phase-cubic}
 \theta_y u_i=Y_i,\qquad
 \prod_{j=0}^2(Y_i+\alpha_j)+27yY_i^3=0 .
\end{equation}
At degree zero the product is the cup product, and \(H\) has
restriction \(-\alpha_i\) at the \(i\)-th auxiliary fixed point.
Thus \(Y_i(0)=-\alpha_i\). At \(\alpha_j=(a+b)/3\), the cubic becomes
\[
 \bigl(Y+(a+b)/3\bigr)^3=(1-\xi)Y^3 .
\]

The fundamental solution equation and \eqref{eq:flat-normalization}
give the dual equation, with \(Y_i/A\) arising from the derivative
of the exponential,
\[
 zA^{-1}\theta_y C_i^{\mathrm{LR}}
   =\bigl(M^{\mathrm{LR}}-(Y_i/A)\mathrm{Id}\bigr)C_i^{\mathrm{LR}},
\]
where \(M^{\mathrm{LR}}\) is the dual of large-radius multiplication
by \(H\). For the auxiliary weights, \(M^{\mathrm{LR}}\) is self-adjoint
for the inverse Poincar\'e pairing, which restricts to the inverse of
\eqref{eq:gram-pairing} at the fiberwise weights. Thus
\[
 zA^{-1}\theta_y\langle C_i^{\mathrm{LR}}(z),C_j^{\mathrm{LR}}(-z)\rangle
 =\frac{Y_j-Y_i}{A}\langle C_i^{\mathrm{LR}}(z),C_j^{\mathrm{LR}}(-z)\rangle .
\]
When \(i\ne j\), the eigenvalues are distinct near \(y=0\), so the
lowest nonzero \(z\)-coefficient would contradict this equality.
For \(i=j\), the pairing is constant in \(y\) and equals one at
\(y=0\) by the fixed-point normalization and \(c_i(-z)=-c_i(z)\).

At \(z=\infty\), the small \(J\)-function gives
\(I/z=\mathbf1+z^{-1}H\log\mathcal Q(y)+O(z^{-2})\).
The \(z^{-1}\) term of \(z^{-3}\mathcal D\) is
\((\sum_j\alpha_j)\theta_y^2\), which annihilates \(\mathbf1\).
Thus the \(z^{-1}\)-coefficient of \(z^{-3}\mathcal D(I/z)=0\)
gives the equation for \(A=\theta_y\log\mathcal Q(y)\) after
factoring the rightmost \(\theta_y\) out of the leading part,
\[
 (1+27y)\theta_y^2 A+27y\theta_y A+6yA=0.
\]
With \(\theta_y=(\xi-1)\partial_\xi\), the equation becomes
\[
 \xi(1-\xi)\partial_\xi^2 A+(1-2\xi)\partial_\xi A-\tfrac29 A=0.
\]
Its holomorphic solution with value \(-1\) at \(\xi=0\) is the
hypergeometric period \(A_\cf\) of \eqref{eq:coordinate}.

\begin{lemma}\label{lem:conifold-derivative}
For the fiberwise weights with \(ab(a+b)\ne0\), the conifold
substitution \eqref{eq:conifold-substitution} commutes with \(\theta_y\)
on the ring generated by \(A,F,X^{\pm1},Y_0,Y_1,Y_2\) over the
weight constants and on its localizations on which the substitution
is defined. It sends \(\mathcal Q\partial_{\mathcal Q}=A^{-1}\theta_y\)
to \(A_\cf^{-1}\theta_y=\partial_t\).
\end{lemma}

\begin{proof}
Since \(F=\theta_y\log A\), the period equation gives
\[
 \theta_y A=AF,\qquad \theta_y F=-F^2-27yXF-6yX,
\]
with the same identities for \((A_\cf,F_\cf)\).
The definition of \(X\) gives \(\theta_y X=X^2-X\), and
\(y=(X^{-1}-1)/27\). By \eqref{eq:phase-cubic}, the logarithmic
derivative of \((Y_i+(a+b)/3)/Y_i\) is \(1/3\) at the fiberwise
weights. Thus \(\theta_y Y_i=-Y_i(Y_i+(a+b)/3)/(a+b)\).
The substitution fixes \(X,Y_i\) and their derivatives, so it
commutes with \(\theta_y\) on the generators. The product and
quotient rules give commutation on the localized rings.

The chain rule for \(\mathcal Q(y)\) gives
\(A^{-1}\theta_y=\mathcal Q\partial_{\mathcal Q}\), and the identity
\(A_\cf=\theta_y t\) gives \(A_\cf^{-1}\theta_y=\partial_t\).
Since \(A_\cf\) is a unit near \(t=0\), the substitution is defined
after inverting \(A\) there.
\end{proof}

\begin{lemma}\label{lem:conifold-flat-columns}
For fixed fiberwise weights with \(ab(a+b)\ne0\), the conifold columns
have holomorphic coefficients on a punctured conifold sector, where
\begin{equation}\label{eq:flat}
 z\partial_t C_i=(M-u_i'\mathrm{Id})C_i,\qquad
 \langle C_i(z,t),C_j(-z,t)\rangle=\delta_{ij},\qquad
 u_i'=\partial_t u_i=\frac{Y_i}{A_\cf}.
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:unit-component-rationality}, rational functions of
\(Y_i\) give the conifold unit coefficients on the punctured sector. At large radius, the dual equation evaluated on \(\mathbf1,H\)
recovers the \(H,H^2\) components successively, using the invertible
coefficient \(X/A^3\) of \(H^2\) in \(H\star H\).
By Lemma~\ref{lem:conifold-derivative}, these two equations specialize
with \(\partial_t\) in place of \(A^{-1}\theta_y\) and with eigenvalue
\(Y_i/A_\cf\). These equations give holomorphic coefficients on the punctured
sector because \(X/A_\cf^3\) is a unit there.
The same substitution gives the dual equation and pairing identity
in \eqref{eq:flat}, since it fixes the Gram matrix \eqref{eq:gram-pairing}.
\end{proof}

\subsection{The spectrum, residue, and holomorphic extension of the columns}

\begin{lemma}\label{lem:local-spectrum}
For fixed weights with \(ab(a+b)\ne0\), the covectors \(v_i\)
extend to a holomorphic orthonormal basis at \(t=0\). The eigenvalues
\(u'_1,u'_2\) have distinct nonzero limits there, and
\(\omega_1,\omega_2\) are holomorphic units. The singular branch has
\(\omega_0(t)=\omega_*t+O(t^2)\), with
\(\omega_*=(\partial_t\omega_0)(0)\). With \(v=v_0(0)\), the simple
pole of \(M\) and the singular branch satisfy
\begin{equation}\label{eq:residue}
 \begin{gathered}
  \Res_{t=0}M=(a+b)P,\qquad P(C)=v\langle v,C\rangle,\\
  u'_0=\frac{a+b}{t}+O(1),\qquad
  \omega_*^2=\frac{1}{3ab(a+b)^3},\qquad v(H)=(a+b)\omega_* .
 \end{gathered}
\end{equation}
Here \(\Res_{t=0}M\) is the coefficient of \(t^{-1}\) in \(M\).
\end{lemma}

\begin{proof}
Let \(\mu_i\) be the three cube roots of unity with \(\mu_0=1\).
At the fiberwise weights, the roots of \eqref{eq:phase-cubic} are
\[
 Y_i=\frac{a+b}{3\bigl(\mu_i(1-\xi)^{1/3}-1\bigr)},
 \qquad (1-\xi)^{1/3}=1+O(\xi).
\]
Since \(t=\xi+O(\xi^2)\), \(Y_0=-(a+b)/t+O(1)\), and \(Y_1,Y_2\)
have distinct nonzero limits. With \(A_\cf(0)=-1\), the relation
\(u'_i=Y_i/A_\cf\) in \eqref{eq:flat} gives the asserted eigenvalues.

The leading equation \(Mv_i=u'_iv_i\) in \eqref{eq:flat},
evaluated on \(\mathbf1,H\) with \eqref{eq:quantum-square}, gives
\[
 v_i(H)=u'_i\omega_i,\qquad
 v_i(H^2)=\left(\frac{A_\cf^2Y_i}{X}
            -\frac{a+b}{2}(1-A_\cf^2)\right)v_i(H).
\]
Substituting in \(\langle v_i,v_i\rangle=1\) using the inverse of
\eqref{eq:gram-pairing} gives
\[
 1=3ab\,\omega_i^2\left(\frac{(a+b)^3}{27}-(a+b)Y_i^2-\frac{2Y_i^3}{X}\right)
   =3ab(a+b)\omega_i^2\bigl(Y_i+(a+b)/3\bigr)^2,
\]
where the last equality uses \eqref{eq:phase-cubic}.

The root formula makes \(Y_i+(a+b)/3\) a unit for \(i=1,2\) and gives
it leading term \(-(a+b)/t\) for \(i=0\). The square roots selected
on the punctured sector therefore extend as units \(\omega_1,\omega_2\)
and as \(\omega_0=\omega_*t+O(t^2)\) with the stated \(\omega_*^2\).
Since \(X^{-1}=\xi\), the product \(Y_0/X\) is holomorphic, and
\(u'_0\omega_0\) extends with value \((a+b)\omega_*\). The coordinate
formulas therefore extend \(v_0\).
For \(i=1,2\) all factors in those formulas are already holomorphic.
The pairing in \eqref{eq:flat} remains orthonormal at \(z=t=0\), so
the extended covectors form a basis.

On the punctured sector, the spectral decomposition in this basis is
\[
 M(C)=\sum_{i=0}^2 u'_i v_i(t)\langle v_i(t),C\rangle .
\]
Only \(u'_0\) has a pole, so the residue is \((a+b)P(C)\).
\end{proof}

\begin{proposition}
\label{prop:local}
For fixed weights with \(ab(a+b)\ne0\), every coefficient
\([z^k]C_i(z,t)\) is holomorphic at \(t=0\).
For \(v=v_0(0)\) there is a scalar series \(U(z)\) such that
\begin{equation}\label{eq:normalization}
 C_0(z,0)=U(z)v,\qquad U(0)=1,\qquad U(z)U(-z)=1 .
\end{equation}
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:conifold-flat-columns}, the coefficients
\(c_{i,k}=[z^k]C_i\) are holomorphic on the punctured sector.
Lemma~\ref{lem:local-spectrum} extends \(c_{i,0}=v_i\) to \(t=0\).
For \(k\ge1\) the coefficient of \(z^k\) in \eqref{eq:flat},
paired with \(v_j\) using self-adjointness, gives
\[
 (u'_j-u'_i)\langle v_j,c_{i,k}\rangle
 =\langle v_j,\partial_t c_{i,k-1}\rangle .
\]
Assume that \(c_{i,k-1}\) extends. For \(j\ne i\), the reciprocal
\((u'_j-u'_i)^{-1}\) extends by Lemma~\ref{lem:local-spectrum}, so
the off-diagonal component extends. When \(i=0\), these reciprocals
and hence the off-diagonal components vanish at \(t=0\).

With \(j=i\) and \(k\) replaced by \(k+1\), the same identity gives
\(\langle v_i,\partial_t c_{i,k}\rangle=0\). Since
\(\langle\partial_t v_i,v_i\rangle=0\), we obtain
\[
 \partial_t\langle v_i,c_{i,k}\rangle
 =\sum_{j\ne i}\langle\partial_t v_i,v_j\rangle
                  \langle v_j,c_{i,k}\rangle .
\]
The right-hand side has a holomorphic primitive on a disk about
\(0\). On the connected punctured sector, the diagonal component
differs from this primitive by a constant and hence extends to the
disk. This completes the induction.
At \(t=0\), the column \(C_0\) is a scalar multiple of \(v\).
Since \(C_0(0,0)=v\), we have \(C_0(z,0)=U(z)v\) with \(U(0)=1\),
and the pairing in \eqref{eq:flat} gives \(U(z)U(-z)=1\).
\end{proof}

\subsection{Partial fractions for the column at the singular eigenvalue}

For the weights in Proposition~\ref{prop:local}, we set
\(\zeta=z/(a+b)\) and normalize the column using \eqref{eq:normalization},
\[
 V(\zeta,t)=\frac{C_0((a+b)\zeta,t)}{U((a+b)\zeta)},
 \qquad V(\zeta,0)=v.
\]
We regard the quotient as a formal series in \(\zeta,t\).
For scalar or covector-valued Laurent series, \(\ord_t\) denotes
the least \(t\)-exponent with nonzero coefficient, with \(\ord_t0=+\infty\).

\begin{lemma}\label{lem:fractions}
There are covector-valued series \(b_j(t)\) such that
\begin{equation}\label{eq:modes}
 V(\zeta,t)=v+\sum_{j\ge1}\frac{b_j(t)}{1+j\zeta},
 \qquad \ord_t b_j\ge j.
\end{equation}
In each \(t\)-degree, the order bound makes the sum finite.
\end{lemma}

\begin{proof}
Let \(P^\perp=\mathrm{Id}-P\), with \(P\) as in \eqref{eq:residue}.
The scalar \(U\) is independent of \(t\), so the flat equation \eqref{eq:flat} gives
\[
 (\zeta t\partial_t+P^\perp)V=tM_{\mathrm{reg}}V,\qquad
 M_{\mathrm{reg}}=\frac{M-u'_0\mathrm{Id}}{a+b}+\frac{P^\perp}{t}.
\]
The residue and eigenvalue in \eqref{eq:residue} make
\(M_{\mathrm{reg}}\) holomorphic at \(t=0\).

Write \(V_d=[t^d]V\) and \(V_0=v\). For \(d\ge1\), we show that \(V_d\)
is the expansion at \(\zeta=0\) of a rational covector that vanishes at
infinity and has at most simple poles at \(-1/j\) for \(1\le j\le d\).
For the induction step, we assume the claim in lower positive
degrees and project the \(t^d\)-coefficient of the equation
for \(V\) to \(v^\perp\). This gives
\[
 (1+d\zeta)P^\perp V_d=P^\perp[t^{d-1}](M_{\mathrm{reg}}V).
\]
The right-hand side uses \(V_0,\ldots,V_{d-1}\), so it is bounded
at infinity and has at most simple poles at \(-1/j\) with \(j<d\).
Division by \(1+d\zeta\) therefore adds at most the simple pole at
\(-1/d\) and gives \(P^\perp V_d(\infty)=0\).

By self-adjointness and \(Mv_0=u'_0v_0\), pairing the flat equation
with \(v_0(t)\) gives \(\zeta\langle v_0(t),\partial_t V\rangle=0\).
Canceling \(\zeta\) and comparing coefficients of \(t^{d-1}\) yields
\[
 d\langle v,V_d\rangle
 =-[t^{d-1}]\langle v_0(t)-v,\partial_t V\rangle .
\]
Since \(v_0(t)-v=O(t)\), the right-hand side depends only on lower
positive degrees and vanishes for \(d=1\). Thus \(PV_d\) also vanishes
at infinity and has at most the earlier simple poles. This completes
the induction for \(V_d\).

The partial fraction expansion of \(V_d\) therefore consists of
\((1+j\zeta)^{-1}\) terms with \(j\le d\). Collecting their coefficients
over all \(d\) gives \eqref{eq:modes} with \(\ord_t b_j\ge j\).
\end{proof}

\subsection{The vanishing period from the unit component}

Set \(J_j(\zeta)=(1-j\zeta)^{-1}\) for \(j\ge1\) and
\(\nu(\zeta)=U(-(a+b)\zeta)\). Thus
\(C_0(-(a+b)\zeta,t)=\nu(\zeta)V(-\zeta,t)\), with \(\nu(0)=1\) by
\eqref{eq:normalization}. Since \(v(\mathbf1)=0\), \eqref{eq:modes} gives
\begin{equation}\label{eq:ell}
 \ell(\zeta,t)=\frac{V(-\zeta,t)(\mathbf1)}{\omega_0(t)}
             =\sum_{j\ge1}d_j(t)J_j(\zeta),
 \qquad d_j(t)=\frac{b_j(t)(\mathbf1)}{\omega_0(t)} .
\end{equation}
The simple zero of \(\omega_0\) in Lemma~\ref{lem:local-spectrum}
and the order bound in \eqref{eq:modes} give \(\ord_t d_j\ge j-1\).
Since \(V(0,t)(\mathbf1)=C_0(0,t)(\mathbf1)=\omega_0(t)\),
we have \(\sum_jd_j(t)=\ell(0,t)=1\).
Only \(d_1\) can have a nonzero constant term, so \(d_1(0)=1\).
The Hodge--FVH change of variables uses the spatial variable
\[
 x(t)=\sum_{j\ge1}\frac{d_j(t)}j,\qquad x(0)=1.
\]

\begin{corollary}\label{lem:period}
The series \(\omega_0\) and \(x\) satisfy
\begin{equation}\label{eq:period}
 \omega_0(t)x(t)=\omega_*t .
\end{equation}
\end{corollary}

\begin{proof}
By \eqref{eq:modes}, each \(t\)-coefficient of \(V\) is rational in
\(\zeta\), so we take its Laurent expansion at \(\zeta=\infty\).
Since \((1+j\zeta)^{-1}=j^{-1}\zeta^{-1}+O(\zeta^{-2})\),
the two components satisfy
\[
 V(\zeta,t)(H)=v(H)+O(\zeta^{-1}),\qquad
 V(\zeta,t)(\mathbf1)=\zeta^{-1}\omega_0(t)x(t)+O(\zeta^{-2}).
\]
Since \(u'_0\in t^{-1}\CC[[t]]\) by \eqref{eq:residue}, each
\(t\)-coefficient of \(u'_0V(\zeta,t)(\mathbf1)\) is a finite sum
of terms that vanish at \(\zeta=\infty\).

The unit component of \eqref{eq:flat} for \(V\) reads
\[
 (a+b)\zeta\partial_t V(\zeta,t)(\mathbf1)
 =V(\zeta,t)(H)-u'_0V(\zeta,t)(\mathbf1).
\]
Comparing constant terms at infinity and using \eqref{eq:residue} gives
\[
 (a+b)\partial_t(\omega_0(t)x(t))=v(H)=(a+b)\omega_* .
\]
Since \(\omega_0(0)x(0)=0\) and \(a+b\ne0\), integration gives
\eqref{eq:period}.
\end{proof}

\section{Stable graph reconstruction and cubic Hodge integrals}\label{sec:graphs}

\subsection{Vertex, edge, and dilaton factors in the graph sum}

Let \(\Gamma\) be a connected graph with no original markings.
A vertex \(v\) has genus \(g_v\), color \(i_v\in\{0,1,2\}\) indicating
its normalized idempotent, \(n_v\) edge flags, and \(k_v\) dilaton leaves.
Each edge pairs two flags, which lie at the same vertex for a loop
\cite{BM}. Cutting an edge leaves both flags as markings at their
original vertices, so it preserves \(n_v\). The forgetful maps for
the dilaton leaves keep these markings.

The vertex integral is over \(\Mbar_{g_v,n_v+k_v}\), with
\(2g_v-2+n_v+k_v>0\). The class \(\psi_h\) is the cotangent class
at the flag or leaf \(h\).
Writing \(V(\Gamma)\) for the vertex set, \(E\) for the number of edges,
and \(k=\sum_v k_v\), we have
\[
 g=\sum_v g_v+E-|V(\Gamma)|+1,\qquad \sum_v n_v=2E.
\]

\begin{lemma}\label{lem:graph-dimension}
Suppose that all graph factors have nonnegative cotangent degree
and each dilaton leaf has degree at least two in its cotangent class.
If the graph integral is nonzero, then
\begin{equation}\label{eq:dilaton-dimension}
 2k_v\le3g_v-3+n_v+k_v,\qquad k_v\le3g_v-3+n_v
 \quad\text{for every }v.
\end{equation}
Then \(E+k\le3g-3\) and \(2g_v-2+n_v>0\) at each vertex.
For fixed \(g\), only finitely many graph types and cotangent
monomials can contribute.
\end{lemma}

\begin{proof}
The dilaton leaves contribute degree at least \(2k_v\) on a space
of dimension \(3g_v-3+n_v+k_v\), giving \eqref{eq:dilaton-dimension}.
The genus formula and the count of flags give
\begin{equation}\label{eq:graph-dimensions}
 \sum_v(2g_v-2+n_v)=2g-2,\qquad
 \sum_v(3g_v-3+n_v+k_v)=3g-3-E+k.
\end{equation}
Thus summing the vertex degree bounds gives \(E+k\le3g-3\).

The bound on \(k_v\) excludes \(g_v=0,\ n_v\le2\) and forces
\(k_v=0\) if \(g_v=1,\ n_v=0\), contrary to stability.
Thus \(2g_v-2+n_v>0\). Since \(|V(\Gamma)|\le E+1\) and
\(g_v\le g\), the bound on \(E+k\) leaves finitely many colored
graph types. The vertex dimensions bound the cotangent exponents.
\end{proof}

The flat-unit \(R\)-matrix reconstruction of a semisimple
cohomological field theory uses the Givental action
\cite{Givental} and \cite[Theorem~2]{Teleman}. We apply
\eqref{eq:conifold-substitution} to the large-radius reconstruction
\cite[equation~(5.48) and section~6.3.3]{BS} and use the full
pairing \(\eta\) to express its factors.

\begin{proposition}\label{prop:conifold-graph-factors}
Fix \(g\ge2\) and weights with \(ab(a+b)\ne0\). In the rescaled
spectral variables \(\zeta,\zeta'\), the full-pairing factors are as follows,
with \(E_{ir}\) at an edge with flag colors \(i,r\).
\begin{gather}
 \text{vertex at }v \quad
   \omega_{i_v}^{-(2g_v-2+n_v+k_v)},\notag\\
 E_{ir}(\zeta,\zeta';t)=
   \frac{\delta_{ir}-\langle C_i(-(a+b)\zeta,t),
                 C_r(-(a+b)\zeta',t)\rangle}{\zeta+\zeta'},
   \label{eq:conifold-graph-factors}\\
 \text{dilaton leaf at color }i\quad
   \zeta\bigl(\omega_i-C_i(-(a+b)\zeta,t)(\mathbf1)\bigr),\notag
\end{gather}
A graph contributes \((a+b)^{3-3g}/|\Aut(\Gamma)|\) times the
integral of these factors over \(\prod_v\Mbar_{g_v,n_v+k_v}\), with
\(\psi_h\) substituted at each flag and leaf. Automorphisms preserve
the graph decorations. Subtracting the constant contribution of
degree zero at large radius from the sum gives \(\GW_g^\cf\).
\end{proposition}

\begin{proof}
Distinct auxiliary weights give distinct eigenvalues \(-\alpha_i\)
at \(y=0\). At the fiberwise weights, \eqref{eq:phase-cubic} and
\(A(0)=1\) give distinct \(Y_i/A\) for small \(y\ne0\), so \(H\)
generates the three-dimensional semisimple quantum algebra.
The \(R\)-matrix uses the columns \eqref{eq:flat-normalization} with
the degree-zero normalization of Appendix~\ref{app:normalization}.

Write \(\omega_i^{\mathrm{LR}}=C_i^{\mathrm{LR}}(0)(\mathbf1)\).
On the \(i\)-th summand, the genus-zero trace is
\((\omega_i^{\mathrm{LR}})^2\), and each handle multiplies it by
\((\omega_i^{\mathrm{LR}})^{-2}\) by the splitting and genus-reduction
axioms \cite[equations~(6.1) and~(2.12)]{KM}.
Each normalized insertion contributes \((\omega_i^{\mathrm{LR}})^{-1}\),
so the vertex factor is \((\omega_i^{\mathrm{LR}})^{2-2g_v-n_v-k_v}\).

The \(R\)-matrix sends the \(i\)-th normalized idempotent to the
\(\eta\)-dual of \(C_i^{\mathrm{LR}}(z)\).
By symplecticity, \(R^{-1}(z)\alpha\) has \(i\)-th coordinate
\(C_i^{\mathrm{LR}}(-z)(\alpha)\). At an edge, contraction with the
inverse metric in the normalized basis gives the large-radius numerator
\(\delta_{ir}-\langle C_i^{\mathrm{LR}}(-z),C_r^{\mathrm{LR}}(-w)\rangle\).
The symplectic identity makes it vanish at \(w=-z\), so division by
\(z+w\) is exact.

The unit translation
\(z(\mathbf1-R^{-1}(z)\mathbf1)\) has \(i\)-th coordinate
\(z(\omega_i^{\mathrm{LR}}-C_i^{\mathrm{LR}}(-z)(\mathbf1))\),
which is divisible by \(z^2\). The vertices of the reconstruction
are stable before inserting these leaves. Hence
Lemma~\ref{lem:translation-cotangent} identifies the product of the
target flag classes and the leaf pushforward with the pushforward
of the product of all source classes. Lemma~\ref{lem:graph-dimension} ensures
that every nonzero integral in this description has a stable target.

By Lemma~\ref{lem:dilaton-labels}, the sum with the \(k\) leaves
labelled uses label-preserving weights and a factor \(1/k!\).
We subtract the coefficient of \(\mathcal Q^0\) at large
radius. This constant is fixed by \eqref{eq:conifold-substitution}.
Lemma~\ref{lem:graph-dimension} gives finiteness in fixed genus,
so the substitution applies term by term. By
Lemma~\ref{lem:local-spectrum}, the eigenvalues are distinct and
the inverted \(\omega_i\) are nonzero for small \(t\ne0\).
Uniqueness of the exact quotient by \(z+w\) ensures that division
commutes with the substitution.

Under \(z=(a+b)\zeta\) and \(w=(a+b)\zeta'\), each unrescaled
edge contributes a multiplier \((a+b)^{-1}\) from its denominator,
and each unrescaled leaf contributes \(a+b\) from its initial factor.
Recovering the original cotangent coefficients divides by
\(a+b\) raised to the total degree in \eqref{eq:graph-dimensions}.
Thus the multiplier of the rescaled integral is
\[
 (a+b)^{-E+k-(3g-3-E+k)}=(a+b)^{3-3g}.
\]
\end{proof}

Replacing \(\eta\) by \(ab\,\eta\) multiplies each normalized covector
and unit coordinate by a chosen square root of \(ab\). The inverse
pairing cancels these two factors at an edge. Hence the ratio of the
full-pairing graph weight to the scaled-pairing weight is
\[
 (ab)^{\frac12\sum_v(2g_v-2+n_v+k_v)-k/2}=(ab)^{g-1},
\]
by \eqref{eq:graph-dimensions}.

\subsection{Partial fractions and vanishing orders of edge coefficients}

By \eqref{eq:flat} and \eqref{eq:normalization},
\(C_0(-(a+b)\zeta,0)=\nu(\zeta)v\) and \(\langle v,v\rangle=1\).
Thus the edge formula \eqref{eq:conifold-graph-factors} gives
\[
 E_*(\zeta,\zeta'):=E_{00}(\zeta,\zeta';0)
   =\frac{1-\nu(\zeta)\nu(\zeta')}{\zeta+\zeta'}.
\]
The identity \(\nu(\zeta)\nu(-\zeta)=1\) makes this division exact.
We expand the correction \(E_{00}-E_*\) and the mixed factors
\(E_{0r}\) in the functions \(J_j\) of \eqref{eq:ell}.
The resulting coefficients give the powers \(t^j\) used for the cut
flags of color \(0\) in the next subsection.

\begin{lemma}\label{lem:edges}
For fixed weights \(a,b\) with \(ab(a+b)\ne0\), the edge factors
with a flag at a vertex of color \(0\) satisfy
\begin{gather}
 \frac{E_{00}-E_*}{\nu(\zeta)\nu(\zeta')}
 =\sum_{i,j\ge1} e_{ij}(t)J_i(\zeta)J_j(\zeta'),
 \qquad e_{ij}(t)=-\frac{\langle b_i(t),b_j(t)\rangle}{1/i+1/j},
 \label{eq:edges00}\\
 \frac{E_{0r}}{\nu(\zeta)}
 =\sum_{i\ge1}J_i(\zeta)m_{ir}(\zeta',t)\quad(r=1,2),
 \label{eq:edges0r}\\
 m_{ir}(\zeta',t)=-iJ_i(-\zeta')\langle b_i(t),C_r(-(a+b)\zeta',t)\rangle .\notag
\end{gather}
The indices \(i,j\) label the partial fractions, and \(r\) is
the color of the other vertex in \eqref{eq:edges0r}. The coefficients
satisfy \(e_{ij}\in t^{i+j}\CC[[t]]\) and
\(m_{ir}\in t^i\CC[[t,\zeta']]\).
\end{lemma}

\begin{proof}
The identity \(C_0(-(a+b)\zeta,t)=\nu(\zeta)V(-\zeta,t)\) gives
the left side of \eqref{eq:edges00} as
\[
 \frac{1-\langle V(-\zeta,t),V(-\zeta',t)\rangle}{\zeta+\zeta'}.
\]
The numerator vanishes at \(t=0\) since \(V(\zeta,0)=v\).
For \(M\ge1\), we clear the denominators of its \(t^M\)-coefficient
with \(\prod_{i=1}^{M}(1-i\zeta)\prod_{j=1}^{M}(1-j\zeta')\).
By \eqref{eq:modes}, the resulting polynomial has degree at
most \(M\) in each variable.
By \eqref{eq:flat} and \eqref{eq:normalization}, the pairing
\(\langle V(-\zeta,t),V(\zeta,t)\rangle\) is one, so the polynomial
vanishes at \(\zeta'=-\zeta\) and is divisible by \(\zeta+\zeta'\).

The quotient polynomial has degree less than \(M\) in each variable,
so the rational quotient is a sum of terms \(J_i(\zeta)J_j(\zeta')\)
with no polynomial part in either variable. For \(1\le i,j\le M\), multiplying by
\((1-i\zeta)(1-j\zeta')\) and evaluating at \((1/i,1/j)\) keeps
only the two pole terms in the pairing. Since \(1/i+1/j\ne0\), this
gives \([t^M]e_{ij}(t)\) in \eqref{eq:edges00}.

For \(r=1,2\), the mixed pairing
\(\langle V(\zeta',t),C_r(-(a+b)\zeta',t)\rangle\) vanishes by
\eqref{eq:flat}. Thus
\[
 \frac{E_{0r}}{\nu(\zeta)}
 =-\frac{\langle V(-\zeta,t)-V(\zeta',t),C_r(-(a+b)\zeta',t)\rangle}
           {\zeta+\zeta'}.
\]
The constant covector \(v\) cancels from the difference of the two
columns. For each \(i\), the partial fractions give the difference
quotient
\[
 \frac{J_i(\zeta)-J_i(-\zeta')}{\zeta+\zeta'}
   =iJ_i(\zeta)J_i(-\zeta').
\]
This proves \eqref{eq:edges0r}. By \eqref{eq:modes}, the factors
\(b_i(t)\) and \(b_j(t)\) have orders at least \(i\) and \(j\).
Since \(C_r\) is holomorphic coefficient by coefficient by
Proposition~\ref{prop:local}, the two formulas give the stated
orders of \(e_{ij}\) and \(m_{ir}\).
\end{proof}

\subsection{Cubic Hodge integrals for color-\texorpdfstring{\(0\)}{0} components}

At each edge with two flags of color \(0\), we expand
\(E_{00}=E_*+(E_{00}-E_*)\). We cut the edges on which the correction
is chosen and the edges with exactly one flag of color \(0\).
Both flags of a cut edge become markings at their original vertices.
The uncut edges determine the connected components, so every internal
edge of a color-\(0\) component carries \(E_*\).

By \eqref{eq:edges00} and \eqref{eq:edges0r}, a cut flag of color \(0\)
with index \(j\) receives \(t^j\nu(\psi)J_j(\psi)\), where \(\psi\) is
the cotangent class at the flag. The factors left on the two types of
cut edges are \(t^{-i-j}e_{ij}\) and \(t^{-i}m_{ir}\), respectively.
They have nonnegative \(t\)-order by Lemma~\ref{lem:edges}.
A cut loop gives two marked flags at the same vertex, and each flag
receives its own factor.

Consider a connected color-\(0\) component of genus \(g'\) with \(n\)
cut flags of indices \(j_1,\ldots,j_n\). Extracting \(\omega_0(t)\)
from each of the \(k_v\) dilaton leaves gives the vertex factor
\(\omega_0(t)^{-(2g_v-2+n_v)}\).
Counting the two flags of each internal edge and the \(n\) cut flags
in the genus calculation of \eqref{eq:graph-dimensions} gives
\(\sum_v(2g_v-2+n_v)=2g'-2+n\). Hence the total vertex factor is
\(\omega_0(t)^{-(2g'-2+n)}\). Lemma~\ref{lem:graph-dimension}
gives \(2g_v-2+n_v>0\) after forgetting the dilaton leaves, so
\(2g'-2+n>0\).

By \eqref{eq:ell}, the rescaled dilaton factor divided by \(\omega_0\)
splits as
\begin{equation}\label{eq:shift}
 \zeta\bigl(1-\nu(\zeta)\ell(\zeta,t)\bigr)
 =\zeta\bigl(1-\nu(\zeta)\bigr)+\nu(\zeta)q_t(\zeta),
 \qquad q_t(\zeta)=\zeta\bigl(1-\ell(\zeta,t)\bigr).
\end{equation}
Since \(\nu(0)=\ell(0,t)=1\), both summands have cotangent degree
at least two. In particular, \(q_t(\zeta)\) is divisible by
\(\zeta^2\).

On the space of stable curves, the Hodge bundle \(\mathbb E\) has
fiber \(H^0(C,\omega_C)\) at a curve \(C\). We use its Chern classes
\(\lambda_i=c_i(\mathbb E)\), with \(\lambda_0=1\).
The polynomial \(\mathcal C_{g'}(c)=\sum_{i=0}^{g'}c^i\lambda_i\)
is denoted by \(\Lambda_{g'}(c)\) in \cite[equation~(4.15)]{DLYZ}
and by \(C_{g'}(c)\) in \cite[equation~(1.3)]{FVH}.
In the latter formula the Chern-polynomial arguments are the
negatives of the Hodge parameters. On each stable space of genus \(g'\), we write the cubic class as
\[
 \Omega_{g'}=\mathcal C_{g'}((a+b)/a)\,
             \mathcal C_{g'}((a+b)/b)\,\mathcal C_{g'}(-1).
\]
Its three arguments satisfy the Calabi--Yau condition of
\cite[equation~(4.15)]{DLYZ}, since their reciprocal sum is
\(a/(a+b)+b/(a+b)-1=0\).

For the descendant series
\(\mathbf q(\zeta)=\sum_{k\ge0}q_k\zeta^k\), the potential is
\[
 \mathcal H_{g'}(\mathbf q)
  =\sum_{\substack{m\ge0\\2g'-2+m>0}}\frac1{m!}
      \int_{\Mbar_{g',m}}\Omega_{g'}\prod_{\beta=1}^m\mathbf q(\psi_\beta).
\]
Here \(q_k\) is the descendant variable denoted by \(t_k\) in
\cite[equation~(1.3)]{FVH}. For \(j\ge1\), the series
\(J_j(\zeta)=\sum_{k\ge0}j^k\zeta^k\) determines the derivative
\(D_j=\sum_{k\ge0}j^k\partial/\partial q_k\), with
\(D_j\mathbf q(\psi)=J_j(\psi)\).

For \(2g'-2+n>0\), the \(n\) derivatives give
\[
 D_{j_1}\cdots D_{j_n}\mathcal H_{g'}(\mathbf q)
   =\sum_{m\ge0}\frac1{m!}
     \int_{\Mbar_{g',n+m}}\Omega_{g'}
       \prod_{\alpha=1}^n J_{j_\alpha}(\psi_\alpha)
       \prod_{\beta=n+1}^{n+m}\mathbf q(\psi_\beta).
\]
In the term with \(n+m\) original factors, the derivatives choose an
ordered list of \(n\) distinct markings. By relabelling, all \((n+m)!/m!\) choices give the same integral,
even if some indices coincide. The initial factor \(1/(n+m)!\) thus leaves \(1/m!\)
for the unassigned markings. When we set \(\mathbf q=q_t\), their
total cotangent degree is at least \(2m\), so a nonzero integral
requires \(2m\le3g'-3+n+m\). Hence \(m\le3g'-3+n\), and the same
dimension bounds every cotangent exponent. The evaluation is therefore
well defined coefficient by coefficient in \(t\).

For the inverse \(R\)-matrix of the twisted point, we use the series
\[
 \Theta(z)=\exp\left(\sum_{k\ge1}
            \frac{B_{2k}z^{2k-1}}{2k(2k-1)}\right),
\]
where \(B_{2k}\) is the \(2k\)-th Bernoulli number.
The odd exponent gives \(\Theta(z)\Theta(-z)=1\).

\begin{lemma}\label{lem:hodge-point-r}
For a point theory with flat unit, twisted by
\(\prod_{\ell=1}^m\mathcal C_{g'}(c_\ell)\) in genus \(g'\), the
inverse \(R\)-matrix acting at a marking is
\[
 R^{-1}(z)=\prod_{\ell=1}^m\Theta(-c_\ell z).
\]
The constants \(c_\ell\) do not depend on \(z\), and the formula
holds for any nonzero constant pairing on the unit.
\end{lemma}

\begin{proof}
The twist has constant term \(1\), so it leaves the degree-zero
theory unchanged. Expanding \(\log\prod_\alpha(1+cx_\alpha)\)
in the Chern roots \(x_\alpha\) of \(\mathbb E\) gives
\((-1)^{d-1}(d-1)!c^d\ch_d(\mathbb E)\) for \(d\ge1\).
For \(g'\ge2\), the positive even Chern characters vanish by
\cite[Corollary~5.3]{Mumford}, since the Hodge bundle is pulled
back from \(\Mbar_{g'}\). In genus one they vanish by pullback
from the one-dimensional \(\Mbar_{1,1}\), and in genus zero the bundle
has rank zero.
Thus
\[
 \log\mathcal C_{g'}(c)
   =\sum_{k\ge1}(2k-2)!\,c^{2k-1}\ch_{2k-1}(\mathbb E).
\]

For pairing \(1\), quantum Riemann--Roch \cite[Theorem~1]{CG} uses
\(\mathcal O-\mathbb E^\vee\), whose odd Chern characters agree
with those of \(\mathbb E\). The degree-zero twisting parameter
vanishes, and the trivial line on the point has only \(\ch_0=1\).
Thus \cite[equation~(7)]{CG} multiplies the coefficient of
\(\ch_{2k-1}(\mathbb E)\) in the logarithm of the twist by
\(B_{2k}z^{2k-1}/(2k)!\) in \(\log R\). Taking the negative for the
inverse gives
\[
 \log R^{-1}(z)
 =-\sum_{\ell=1}^m\sum_{k\ge1}
       \frac{B_{2k}(c_\ell z)^{2k-1}}{2k(2k-1)} .
\]
Exponentiating gives the product in the statement.

For a nonzero unit pairing \(\lambda\), the vertex factors in the
unit basis acquire \(\lambda^{1-g_v}\) and the inverse metric at
each edge acquires \(\lambda^{-1}\). The product on a connected graph
is \(\lambda^{\sum_v(1-g_v)-E}=\lambda^{1-g'}\), which is the change
in the twisted point theory under metric rescaling. Hence the scalar
\(R^{-1}\) is unchanged.
\end{proof}

\begin{proposition}\label{prop:component}
For \(g',n\ge0\) with \(2g'-2+n>0\), suppose that the \(n\) labelled
cut flags have indices \(j_1,\ldots,j_n\). The sum over the connected
color-\(0\) graphs of genus \(g'\) with these flags, including the
assigned powers of \(t\), is
\begin{equation}\label{eq:component}
 \omega_0(t)^{-(2g'-2+n)}\,t^{\sum_{\alpha=1}^n j_\alpha}
 \left.(D_{j_1}\cdots D_{j_n}\mathcal H_{g'})(\mathbf q)\right|_{\mathbf q=q_t}.
\end{equation}
The evaluation \(\mathbf q=q_t\) is made after differentiation. When
\(n=0\), the exponent of \(t\) is zero and no derivatives are taken.
After assigning the powers of \(t\) to the cut flags, the factors
left on the cut edges and on the subgraph of vertices of colors
\(1,2\) are regular coefficient by coefficient in \(t\).
\end{proposition}

\begin{proof}
For the twist by \(\Omega_{g'}\) with pairing \(1\), Lemma~\ref{lem:hodge-point-r}
gives the inverse \(R\)-matrix in the variable \(\zeta\) as
\[
 \Theta(-(a+b)\zeta/a)\Theta(-(a+b)\zeta/b)\Theta(\zeta).
\]
Corollary~\ref{lem:gamma-normalization} identifies this product with
\(U(-(a+b)\zeta)=\nu(\zeta)\).
The rank-one edge factor is therefore
\((1-\nu(\zeta)\nu(\zeta'))/(\zeta+\zeta')=E_*\), and the unit
translation is \(\zeta(1-\nu(\zeta))\).

After extracting the common factors \(\omega_0^{-(2g'-2+n)}\)
and \(t^{\sum_\alpha j_\alpha}\), we regard the cut flags as markings
carrying \(J_{j_\alpha}\). At a cut flag, \(R^{-1}\) gives exactly
\(\nu(\psi)J_{j_\alpha}(\psi)\). In \eqref{eq:shift}, the term
\(\nu(\zeta)q_t(\zeta)\) gives a marking carrying \(q_t\) with the
same leg action, while the other term is the unit translation.
The degree-zero point theory with pairing \(1\) gives vertex factor \(1\).

Fix the \(n\) cut labels and \(m\) labels for the \(q_t\)-markings.
The forgetful maps remove only the unit-translation markings,
whose cotangent degrees are at least two. The targets are stable
by Lemma~\ref{lem:graph-dimension}. By Lemma~\ref{lem:translation-cotangent},
multiplication by the unit-translation insertions allows us to
replace the cotangent powers at the other markings and the internal
edge flags by their pullbacks from the targets. Thus the forgetful
pushforward acts on the product of the translation insertions.

At fixed \(m\), the factors and pushforwards just identified give
the flat-unit \(R\)-matrix action of Lemma~\ref{lem:hodge-point-r}
on \(\Mbar_{g',n+m}\), evaluated on \(J_{j_1},\ldots,J_{j_n}\)
and \(m\) copies of \(q_t\). By Lemma~\ref{lem:dilaton-labels}, the
unit-translation markings carry the factorial of that action, and
the \(q_t\)-markings contribute \(1/m!\).
Thus the Hodge integrals sum to the directional derivative of
\(\mathcal H_{g'}\) at \(\mathbf q=q_t\). Restoring the common
factors gives \eqref{eq:component}.

At a vertex of color \(i\in\{1,2\}\), \(\omega_i\) is a holomorphic
unit by Lemma~\ref{lem:local-spectrum}. Each coefficient of \(C_i\) is holomorphic by
Proposition~\ref{prop:local}, so the vertex and dilaton factors
are holomorphic.
For \(i,r\in\{1,2\}\), the numerator of \(E_{ir}\) belongs to
\(\CC\{t\}[[\zeta,\zeta']]\) and vanishes at \(\zeta'=-\zeta\)
by \eqref{eq:flat}. By a linear change of variables, the kernel of
this substitution is generated by \(\zeta+\zeta'\).
Thus the quotient has holomorphic coefficients in \(t\).
The cut-edge remainders are regular by Lemma~\ref{lem:edges}.
\end{proof}

\section{The conifold polar part in each refined sector}\label{sec:regularity}

\subsection{Integer-time variables for the cubic Hodge potential}

We specialize the weights to apply the integer-time gap theorem
\cite[Theorem~1.4]{FVH} to the Hodge coefficients in
\eqref{eq:component}. Fix \(N\in\mathbb Z_{>0}\) and nonzero weights
with
\begin{equation}\label{eq:special}
 a:b=-N:(N+1).
\end{equation}
The ratio gives \(ab(a+b)\ne0\). By \cite[equation~(1.3)]{FVH},
the Chern-polynomial arguments are \(-p_{\mathrm H},-q_{\mathrm H},-r_{\mathrm H}\).
Matching them with \(-1,(a+b)/a,(a+b)/b\) gives
\[
 (p_{\mathrm H},q_{\mathrm H},r_{\mathrm H})
  =\left(1,\frac1N,-\frac1{N+1}\right).
\]
This is the rational case \((m,n)=(1,N)\) of
\cite[equation~(1.12)]{FVH}. The integers \(1,N\) are coprime and
\(p_{\mathrm H}=1\), as required by the theorem.

The time indices form the union
\(p_{\mathrm H}\mathbb Z_{>0}\cup q_{\mathrm H}\mathbb Z_{>0}\)
\cite[equation~(1.5)]{FVH}. Every positive integer \(j\) belongs
to both sets, but the two binomial coefficients in
\cite[equation~(1.6)]{FVH} agree:
\(\binom{(N+1)j}{j}=\binom{(N+1)j}{Nj}\).
Thus each \(j\) gives a single time \(\tau_j=T_j\).
We write \(\boldsymbol\tau=(\tau_j)_{j\ge1}\) and set the
noninteger times to zero, as in the gap theorem.

Summing the descendant change of variables
\cite[equation~(1.9)]{FVH} against the powers of \(\zeta\), with
our \(q_k\) in place of their \(t_k\), gives
\begin{equation}\label{eq:fvh-time}
 \mathbf q(\zeta)=x+\zeta-J_1(\zeta)+
          \sum_{j\ge1}\gamma_j\tau_j J_j(\zeta),\qquad
 \gamma_j=Nj\binom{(N+1)j}{j}.
\end{equation}
Here the constant \(-1\) in each descendant coordinate sums to
\(-J_1(\zeta)\), and \(j/(p_{\mathrm H}q_{\mathrm H})=Nj\) gives
the factor \(Nj\) in \(\gamma_j\). We denote the potential after
this substitution by \(\widetilde{\mathcal H}_{g'}(x,\boldsymbol\tau)\).
At fixed \(x\) and all other times, \(\partial_{\tau_j}\mathbf q(\zeta)
=\gamma_jJ_j(\zeta)\). Hence the chain rule gives
\[
 \partial_{\tau_j}\widetilde{\mathcal H}_{g'}
 =\gamma_j(D_j\mathcal H_{g'})(\mathbf q).
\]
Since \(\gamma_j\ne0\) for \(N,j\ge1\), every cut flag of index \(j\)
in \eqref{eq:component} contributes one factor of
\(\gamma_j^{-1}\partial_{\tau_j}\), even when indices coincide.

By \eqref{eq:ell} and \(\zeta J_j=(J_j-1)/j\), the series
\(q_t=\zeta(1-\ell)\) has the form
\[
 q_t(\zeta)=x(t)+\zeta-J_1(\zeta)
       +\sum_{j\ge1}\bigl(\delta_{j1}-d_j(t)/j\bigr)J_j(\zeta).
\]
Thus \eqref{eq:fvh-time} gives \(x=x(t)\) and
\(\tau_j(t)=(\delta_{j1}-d_j(t)/j)/\gamma_j\).
For \(j=1\) the constant term cancels because \(d_1(0)=1\).
For \(j\ge2\), we use \(\ord_t d_j\ge j-1\).
Together with \(x(0)=1\), these give
\begin{equation}\label{eq:time-order}
 x(t)-1\in t\CC[[t]],\qquad
 \ord_t\tau_1(t)\ge1,\qquad \ord_t\tau_j(t)\ge j-1\quad(j\ge2).
\end{equation}

\begin{lemma}\label{lem:time-evaluation}
At the weights \eqref{eq:special}, fix \(g'\ge0\). Each coefficient
of \(\widetilde{\mathcal H}_{g'}\) in \(x-1\) and the integer times
is a finite sum of Hodge integrals. After any fixed list of
integer-time derivatives, possibly empty, the substitution
\(x=x(t)\), \(\tau_j=\tau_j(t)\) is well defined coefficient by
coefficient in \(t\).
\end{lemma}

\begin{proof}
At \(x=1\) and \(\boldsymbol\tau=\mathbf0\), the descendant series is
\(1+\zeta-J_1(\zeta)=-\sum_{k\ge2}\zeta^k\).
A fixed monomial of degree \(d\) in \(x-1\) and the times uses \(d\)
markings, and any \(r\) other markings come from this base series.
For a nonzero integral on a stable \(\Mbar_{g',r+d}\), the latter
markings contribute at least \(2r\) to codimension, so
\(2r\le3g'-3+r+d\) and \(r\le3g'-3+d\). The dimension also bounds
every cotangent exponent, so the coefficient is a finite sum.

By \eqref{eq:time-order}, after substitution and modulo \(t^{M+1}\)
with \(M\ge0\), only monomials of degree at most \(M\) in
\(x-1,\tau_1,\ldots,\tau_{M+1}\) can contribute. This bound applies
to the monomials remaining after the fixed list of derivatives.
For each such monomial, restoring the differentiated time factors
with their multiplicities recovers its original monomial. Its
coefficient is finite by the dimension bound above, which proves
the claim also after differentiation.
\end{proof}

\subsection{Pole bounds for color-\texorpdfstring{\(0\)}{0} component contributions}

Fix a connected color-\(0\) component and the weights \eqref{eq:special}.
For \(g'\ge2\), the integer-time coefficients are given by
\cite[equation~(1.15)]{FVH}
\begin{equation}\label{eq:time-coefficients}
 \begin{aligned}
  \widetilde{\mathcal H}_{g'}(x,\mathbf0)&=R_{g'}x^{2-2g'},\\
  [\tau_{i_1}\cdots\tau_{i_m}]\widetilde{\mathcal H}_{g'}
  &=c_{i_1,\ldots,i_m}x^{\sum_{\alpha=1}^m(i_\alpha-1)-(2g'-2)}
       \qquad (m>0).
 \end{aligned}
\end{equation}
Here \(R_{g'}\) and \(c_{i_1,\ldots,i_m}\) are scalars.
By \cite[Theorem~1.4]{FVH},
\(\widetilde{\mathcal H}_{g'}-R_{g'}x^{2-2g'}\in\CC[[x,\boldsymbol\tau]]\).
Each fixed time coefficient in \eqref{eq:time-coefficients}
is a Laurent monomial in \(x\) times a scalar. Thus the scalar
vanishes for a nonconstant time monomial with negative \(x\)-exponent.
The expansion at \(x=1\) is of the same Laurent monomial, so this
vanishing holds before substitution of \(x=x(t)\).

\begin{proposition}\label{prop:regular}
Under the specialization \eqref{eq:special}, all terms of
\eqref{eq:component} are regular at \(t=0\) except possibly the
contribution from \(\widetilde{\mathcal H}_{g'}(x,\mathbf0)\) when
\(n=0\) and \(g'\ge2\). This contribution is
\(R_{g'}(\omega_0(t)x(t))^{2-2g'}\).
\end{proposition}

\begin{proof}
Let \(r_j\) count the cut flags of index \(j\), so that \(\sum_jr_j=n\).
For a time monomial \(\prod_j\tau_j^{m_j}\), the cut derivatives
give zero if \(m_j<r_j\) for some \(j\). Otherwise the chain rule
for \eqref{eq:fvh-time} gives the differentiated monomial
\[
 \prod_j \frac{m_j!}{(m_j-r_j)!\,\gamma_j^{r_j}}\,
          \tau_j^{m_j-r_j},
\]
with the coefficient in \(x\) unchanged. Write
\(w=\sum_j(j-1)m_j\) for the weight of the original monomial.

The \(x\)-coefficient gives nonnegative \(t\)-order because
\(x(t)=1+O(t)\). For \(g'\ge2\) this follows from
\eqref{eq:time-coefficients}, and for \(g'=0,1\) from the
expansion at \(x=1\) in Lemma~\ref{lem:time-evaluation}.
The cut flags contribute \(\sum_j jr_j\) to the order, and the
remaining time factors contribute at least
\(\sum_j(j-1)(m_j-r_j)\) by \eqref{eq:time-order}.
Since \(\omega_0\) has a simple zero, the denominator in
\eqref{eq:component} has order \(2g'-2+n\). The resulting lower
bound is
\begin{equation}\label{eq:valuation}
 \sum_j jr_j+\sum_j(j-1)(m_j-r_j)-(2g'-2+n)
   =w-(2g'-2).
\end{equation}
Since \(w\ge0\), the bound is nonnegative for \(g'=0,1\).
For \(g'\ge2\), the \(x\)-exponent in \eqref{eq:time-coefficients}
is \(w-(2g'-2)\). By the vanishing criterion above, every nonconstant original time
monomial with a nonzero coefficient contributes with nonnegative
order.

If \(n>0\), the cut derivatives send the original constant term to zero.
For \(n=0\) and \(g'\ge2\), evaluation of the constant term in
\eqref{eq:time-coefficients} and multiplication by
\(\omega_0(t)^{2-2g'}\) give \(R_{g'}(\omega_0(t)x(t))^{2-2g'}\).
Since \(\omega_0(t)x(t)\) has a simple zero, this term has a pole
of order \(2g'-2\) whenever \(R_{g'}\ne0\).
\end{proof}

\subsection{The polar term at special weights and polynomial interpolation}
\label{sec:interpolation}

At the weights \eqref{eq:special}, Proposition~\ref{prop:regular}
leaves one possible source of poles in a color-\(0\) component.
To apply the proposition to the regrouped graph sum, we bound the
index assignments at each Laurent degree.

\begin{lemma}\label{lem:cut-finiteness}
For \(g\ge2\) and \(M\in\mathbb Z\), a cut-index assignment can
contribute to the coefficient of \(t^M\) only if the sum of its indices
is at most \(M+2g-2\). For each such assignment, only finitely many
terms contribute to a fixed coefficient. Thus the regrouped graph sum
is defined coefficient by coefficient at the weights \eqref{eq:special}.
\end{lemma}
\begin{proof}
By Proposition~\ref{prop:conifold-graph-factors} and
Lemma~\ref{lem:graph-dimension}, the graph types and cotangent degrees
range over finite sets before cutting. Each graph has finitely many
choices of edges to cut.

After extracting \(\omega_i\) from each dilaton leaf of color \(i\),
the vertex factor is \(\omega_i^{-(2g_v-2+n_v)}\).
The remaining leaf factor at color \(0\) is regular by
\eqref{eq:shift}. At vertices of colors \(1,2\), the remaining leaf factors
are regular because Proposition~\ref{prop:component} gives
holomorphic numerators and the \(\omega_i\) are units.
The same proposition gives regularity of the uncut edges between
vertices of colors \(1,2\), and \(E_*\) is independent of \(t\).
Since Lemma~\ref{lem:graph-dimension} gives stability after forgetting
all dilaton leaves, \eqref{eq:graph-dimensions} implies
\[
 \sum_{v:\,i_v=0}(2g_v-2+n_v)\le
 \sum_v(2g_v-2+n_v)=2g-2 .
\]
Thus the simple zero of \(\omega_0\) gives a total pole order of at
most \(2g-2\) from the color-\(0\) vertices.

By Lemma~\ref{lem:edges}, extracting \(t^j\) from each cut flag of
index \(j\) at a color-\(0\) vertex leaves regular cut-edge coefficients.
Hence a term with cut indices \(j_1,\ldots,j_n\) has order at least
\(\sum_{\alpha=1}^n j_\alpha-(2g-2)\). Since the indices are positive,
this bound leaves finitely many assignments at each Laurent degree.
For each assignment, the original graph and cotangent degree bounds
leave finitely many terms at that degree.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gap}]
First we work at the weights \eqref{eq:special}.
Lemma~\ref{lem:cut-finiteness} justifies expanding and regrouping
each Laurent coefficient. The automorphisms of an original graph
\(\Gamma\) act on its cut choices and index assignments. Relabelling
the flags preserves the assigned factors and their integrals, so all
terms in an orbit agree.
By the orbit--stabilizer formula, the sum of the weights
\(1/|\Aut(\Gamma)|\) over an orbit is the reciprocal of the order of
the stabilizer of a representative assignment.
Equation~\eqref{eq:glued-graph-weight}
expresses that weight in terms of the contracted graph and its
decorations. For each fixed assignment, Lemma~\ref{lem:time-evaluation}
justifies evaluating the derivatives in \eqref{eq:component}
through degree \(M+2g-2\) to compute the coefficient of \(t^M\),
by the pole bound in Lemma~\ref{lem:cut-finiteness}.
The regular terms in Proposition~\ref{prop:regular} therefore sum
to a series in \(\CC[[t]]\).

A color-\(0\) component without cut flags contains every edge
incident to its vertices, since a cut would leave a flag at the
incident vertex. By connectedness it is the whole graph, of genus
\(g\), with every edge carrying \(E_*\). Thus the only possible polar contribution is the sum over these
graphs, namely the original time-constant contribution of
\eqref{eq:component} with \(n=0\). Proposition~\ref{prop:regular} gives this contribution in the
rescaled graph sum, and Proposition~\ref{prop:conifold-graph-factors}
restores the factor \((a+b)^{3-3g}\). Using the exact period identity
\(\omega_0(t)x(t)=\omega_*t\) of Corollary~\ref{lem:period}, the
residue \eqref{eq:residue}, and the Barnes identity
\eqref{eq:barnes-special}, we obtain
\[
 (a+b)^{3-3g} R_g(\omega_0(t)x(t))^{2-2g}
  =(3ab)^{g-1}R_g\,t^{2-2g}
  =\beta_{2g-2}(a,b)T^{2-2g}.
\]
Thus at every specialization \eqref{eq:special}, all negative
Laurent coefficients of the difference in the theorem vanish in
\(t\) and hence in \(T=t/\sqrt{-3}\).

The large-radius sector \(F^{(n,h)}\), denoted by
\(\mathscr F_{n,h}\) in Brini and Schuler, belongs to
\(\QQ[X^{\pm1},F]\) for \(n+h\ge2\) by \cite[Theorem~5.12]{BS}.
By \eqref{eq:conifold-substitution}, \(F_\cf^{(n,h)}\) belongs to
\(\QQ[X^{\pm1},F_\cf]\). Here \(X=\xi^{-1}\) and
\(F_\cf=\theta_y\log A_\cf\) is holomorphic at \(\xi=0\), since
\(A_\cf\) is a holomorphic unit there. Thus each sector is
meromorphic at the conifold, with a convergent Laurent expansion
also in \(T\), since \(t=\xi+O(\xi^2)\).

For interpolation, we regard \(a,b\) as independent and invert \(ab\).
The refined-sector expansion gives
\((ab)^{1-g}\GW_g^\cf=\sum_{n=0}^g L^n F_\cf^{(n,g-n)}\)
for \(L=(a+b)^2/(ab)\). By \eqref{eq:barnes-coefficient},
\[
 ab\,\beta_{2g-2}(a,b)
  =(2g-3)!\,[u^{2g}]
     \frac{au/2}{\sinh(au/2)}\,\frac{bu/2}{\sinh(bu/2)}.
\]
In each factor the \(u\)-degree equals the degree in its weight.
Hence the coefficient is symmetric and homogeneous of degree \(2g\).
The weight decomposition following \eqref{eq:refined-localization}
uses the monomials \((a+b)^{2n}(ab)^{g-n}\) for \(0\le n\le g\).
After dividing by \((ab)^g\), we obtain a polynomial in \(L\)
of degree at most \(g\) for \((ab)^{1-g}\beta_{2g-2}(a,b)\).

For any integer \(r>0\), the coefficient of \(T^{-r}\) in
\((ab)^{1-g}(\GW_g^\cf-\beta_{2g-2}(a,b)T^{2-2g})\)
is therefore a polynomial in \(L\) of degree at most \(g\) with
coefficients independent of \(a,b\). It vanishes at the infinitely
many distinct values \(L=-1/(N(N+1))\) from \eqref{eq:special},
so it vanishes identically. Its \(L^n\)-coefficient gives the
vanishing of every negative Laurent coefficient in the sector
\(F_\cf^{(n,g-n)}\) after subtracting its Barnes term.
Thus the meromorphic remainders extend holomorphically at \(T=0\).
The weight basis introduces denominators only in \(ab\), so the same
conclusion holds at \(a+b=0\) if \(ab\ne0\).
\end{proof}

\appendix

\section{Gamma normalization of the conifold column}\label{app:normalization}

\subsection{Large-radius normalization of the oscillatory integrals}

We identify the unit component of the normalized flat column with a
stationary phase series. In Appendix~\ref{app:singular-saddle}, we
continue this component to the punctured conifold sector and use its
derivative to compute the normalization \(U(z)\) in
\eqref{eq:normalization}.

By \cite[section~6.1]{BS}, the mirror phase and logarithmic measure
in the torus coordinates \(q_0,q_1,q_2\) are
\begin{equation}\label{eq:mirror-phase}
 \begin{gathered}
 \mathcal W=\sum_{j=0}^2(q_j-\alpha_j\log q_j)+\rho,\qquad
 \rho=(q_0q_1q_2/y)^{1/3},\\
 d\Omega=\tfrac13\,d\log q_0\wedge d\log q_1\wedge d\log q_2 .
 \end{gathered}
\end{equation}
For the large-radius calculation, assume that the auxiliary weights
\(\alpha_j\) are pairwise distinct and nonzero and that \(ab\ne0\).
For each critical point we use compatible local branches of the
logarithms and cube root. Let \(I_i[f]\) be the formal stationary phase
expansion of \(e^{\mathcal W/z}f\,d\Omega\) at the \(i\)-th critical point,
in the positive-phase convention of \eqref{eq:flat-normalization}.
We include the exponential \(e^{\mathcal W_i/z}\) of the critical value
and omit the common Gaussian power \(z^{3/2}\).

If \(f\) is independent of \(q_j\) and \(y\), integration by parts in
\(\log q_j\) gives \(I_i[(q_j-\alpha_j+\rho/3)f]=0\).
Differentiation at fixed \(q\) gives
\(z\theta_y I_i[f]=I_i[-\rho f/3]\) because
\(\theta_y\mathcal W=-\rho/3\). In the local formal expansion, moving
the critical point under differentiation contributes a total derivative
that vanishes by Gaussian integration by parts.

The two recurrences are
\[
 (z\theta_y+\alpha_j)I_i[f]=I_i[q_jf],
 \qquad
 (3z\theta_y+kz)I_i[\rho^k]=-I_i[\rho^{k+1}]
 \quad(k\ge0),
\]
where the second identity uses \(\theta_y\rho^k=-k\rho^k/3\).
We iterate the first identity with distinct \(j\) because the
coordinates already inserted are independent of the new \(q_j\).
Next we iterate the second identity for \(k=0,1,2\). Thus the two
products in \(\mathcal D\) of \eqref{eq:mirror-unit} give
\(I_i[q_0q_1q_2]\) and \(-yI_i[\rho^3]\), respectively. Since
\(q_0q_1q_2=y\rho^3\), we have
\begin{equation}\label{eq:oscillatory-pf}
 \mathcal D I_i[1]=0.
\end{equation}

The critical equations are \(q_j=\alpha_j-\rho/3\).
Substituting them into \(q_0q_1q_2=y\rho^3\) gives the cubic
\eqref{eq:phase-cubic} for \(-\rho/3\). On the branch
\(q_i\to0\) at \(y=0\), this root tends to \(-\alpha_i\), so it equals
\(Y_i\). The derivatives with respect to \(q_j\) vanish at the critical
point, and hence
\(\theta_y\mathcal W_i=-\rho/3=Y_i=\theta_yu_i\).
Thus \(\mathcal W_i-u_i\) is independent of \(y\).

On this branch \(q_j\to\alpha_j-\alpha_i\) for \(j\ne i\) and
\(\rho\to3\alpha_i\). We use \(\rho\) in place of \(q_i\) via
\(q_i=y\rho^3/\prod_{j\ne i}q_j\). On compatible branches the phase
\(\mathcal W+\alpha_i\log y\) is holomorphic in these coordinates at
\(y=0\), where its value is
\[
 \rho-3\alpha_i\log\rho
 +\sum_{j\ne i}\bigl(q_j-(\alpha_j-\alpha_i)\log q_j\bigr).
\]
At fixed \(y\) the identity
\(d\log q_i=3\,d\log\rho-\sum_{j\ne i}d\log q_j\)
makes \(d\Omega\) the product of the three logarithmic measures up to
sign. The limiting Hessian in logarithmic coordinates is diagonal
with nonzero entries \(3\alpha_i\) and \(\alpha_j-\alpha_i\) for \(j\ne i\).
Thus each coefficient of \(e^{-\mathcal W_i/z}I_i[1]\) extends
holomorphically to \(y=0\) and is computed using the limiting phase
and measure.

The three scalar integrals at \(y=0\) have the form in the next
lemma. The same formula applies to the radial integral at the conifold.

\begin{lemma}\label{lem:stationary-gamma}
For \(w\ne0\), the stationary phase expansion of
\(e^{(u-w\log u)/z}\,du/u\) at \(u=w\), divided by its leading
Gaussian term including the critical-value exponential, is
\(\Theta(-z/w)\).
\end{lemma}
\begin{proof}
For \(w>0\) and \(z<0\), the integral over \(0<u<\infty\) is
\((-z)^{-w/z}\Gamma(-w/z)\) by \(u=(-z)s\).
Stirling's expansion of \(\log\Gamma(-w/z)\) gives
\(\Theta(-z/w)\) after the leading term is removed.
In the coordinate \(u=we^s\) the measure is \(ds\) and every phase
derivative of order at least two at the critical point is \(w\).
After dividing by the leading term the coefficients are rational in
\(w\), so the formula extends to all \(w\ne0\).
\end{proof}

In the \(i\)-th fixed-point chart, the base coordinates are ratios
to the \(i\)-th homogeneous coordinate. The canonical fiber coordinate,
of auxiliary weight zero before the quotient, is multiplied by the
cube of the same homogeneous coordinate. Thus the three Hessian
entries at \(y=0\) are the tangent weights of \(K_{\PP^2}\). The other
two tangent weights of \(Z\) are \(-a,-b\). For each weight \(w\), the
equivariant Hodge factor divided by \(w^{g'}\) is
\[
 w^{-g'}e(\mathbb E^\vee\otimes\CC_w)=\mathcal C_{g'}(-1/w).
\]
By Lemma~\ref{lem:hodge-point-r}, the inverse \(R\)-matrix of this
fixed-point theory contributes \(\Theta(z/w)\) for each weight.
Thus the degree-zero normalized column has the \(R\)-factor
\(\prod_w\Theta(-z/w)\), since \(\Theta(z/w)^{-1}=\Theta(-z/w)\).
Its leading unit component is \((\prod_w w)^{-1/2}\), the chosen
square root of the fixed-point pairing.

By Lemma~\ref{lem:stationary-gamma}, the stationary phase series
after removal of the exponential has the three Gamma factors of
\(K_{\PP^2}\) at \(y=0\). Its leading coefficient is the reciprocal
square root of the product of those three weights, up to the
constant from the Gaussian and orientation conventions. Multiplying by \(\Theta(z/a)\Theta(z/b)\) supplies the two factors
from the trivial summands. The leading coefficients match after
rescaling by \((ab)^{-1/2}\) up to the same conventions and
square-root choices. This also matches the entire \(z\)-series of
the unit components at \(y=0\).

The normalized unit component with its exponential restored satisfies
the same scalar equation \eqref{eq:oscillatory-pf} by
\eqref{eq:mirror-unit} and \eqref{eq:flat-normalization}.
The identity \(\theta_y\mathcal W_i=\theta_yu_i\) lets us restore a
common exponential
\[
 y^{-\alpha_i/z}\exp(V_i(y)/z),\qquad
 V_i(0)=0,\qquad \theta_y V_i=Y_i+\alpha_i .
\]
Here \(V_i\) is holomorphic at \(y=0\) because \(Y_i+\alpha_i\) vanishes
there. Restoring \(\exp(V_i/z)\) introduces only finitely many negative
\(z\)-powers at each \(y\)-degree of the stationary phase series. On
the flat-solution side, the \(i\)-th fixed-point value of \(I/z\)
in \eqref{eq:mirror-unit} has the factor \(y^{-\alpha_i/z}\), with
rational \(z\)-coefficients at each \(y\)-degree in the remaining
series. The factor \(e^{-c_i(z)}\) in \eqref{eq:flat-normalization}
preserves their Laurent series at \(z=0\). Thus both solutions have
the form \(y^{-\alpha_i/z}\sum_{d\ge0}f_d(z)y^d\) with
\(f_d(z)\in\CC((z))\).

For \(d\ge1\), the coefficient of \(y^{d-\alpha_i/z}\) in the scalar
equation gives
\[
 \prod_{j=0}^2(dz+\alpha_j-\alpha_i)\,f_d(z)
 =-\prod_{k=0}^2\bigl(3((d-1)z-\alpha_i)+kz\bigr) f_{d-1}(z).
\]
Since the multiplier on the left is invertible in \(\CC((z))\),
the full series \(f_0\) determines the solution in every higher
\(y\)-degree.
Consequently \(C_i^{\mathrm{LR}}(z)(\mathbf1)\) is the matched
nonzero constant multiple of
\begin{equation}\label{eq:lr-stationary-unit}
 \Theta(z/a)\Theta(z/b)\,e^{-\mathcal W_i/z}I_i[1].
\end{equation}

The stationary phase coefficients continue on the chosen branch
wherever the critical point is nondegenerate. To specialize the
auxiliary weights to \(\alpha_j=(a+b)/3\) with \(ab(a+b)\ne0\),
we keep \(y\ne0,-1/27\) fixed. At these weights the critical
equations give the common value \(q=(a+b)/3-\rho/3\) of the \(q_j\).
The logarithmic Hessian has diagonal part \(qI_3\) and the
rank-one term with all entries \(\rho/9\). Its eigenvalues
are \(q,q,q+\rho/3=(a+b)/3\), which are nonzero since the
critical point lies in the torus. The critical point and its
stationary phase coefficients therefore extend locally in the
weights. The matching constant also extends, since its weight
factor is \((ab)^{-1/2}\). This gives \eqref{eq:lr-stationary-unit}
at the common weights on the chosen punctured branch.

\subsection{The Gamma factor from the singular critical point}
\label{app:singular-saddle}

\begin{lemma}\label{lem:unit-component-rationality}
At the fiberwise weights with \(ab(a+b)\ne0\), the coefficients of
\(C_i^{\mathrm{LR}}(z)(\mathbf1)\) are rational in \(Y_i\), with
constants in the weights and their chosen square roots. These
expressions also give \(C_i(z,t)(\mathbf1)\) on the corresponding
punctured conifold sector, where each coefficient is holomorphic.
\end{lemma}
\begin{proof}
At the common auxiliary weights, \eqref{eq:lr-stationary-unit}
holds with \(q_j=Y_i+(a+b)/3\) and \(\rho=-3Y_i\) at the critical
point. In the logarithmic coordinates, derivatives of
\eqref{eq:mirror-phase} of order at least two are linear combinations
of \(q_j\) and \(\rho\). The logarithm terms are linear, and
differentiating \(\rho\) multiplies it by \(1/3\).
The logarithmic measure is constant in these coordinates.

By the Hessian calculation after \eqref{eq:lr-stationary-unit}, the
determinant is \(\frac{a+b}{3}(Y_i+(a+b)/3)^2\). On the chosen
branch its square root is \((Y_i+(a+b)/3)\) times a nonzero
weight constant. The stationary phase coefficients after removal
of the exponential use only the phase derivatives, the inverse
Hessian, and the reciprocal determinant square root. They are
therefore rational in \(Y_i\), with denominators nonzero when
\(Y_i+(a+b)/3\ne0\). The remaining factors in
\eqref{eq:lr-stationary-unit} depend only on the weights.

The conifold substitution \eqref{eq:conifold-substitution} fixes
these expressions on the corresponding branch of the cubic
\eqref{eq:phase-cubic}. The critical coordinates are nonzero on the
punctured conifold sector, so the same rational functions give
holomorphic coefficients of \(C_i(z,t)(\mathbf1)\) there.
\end{proof}

To recover the \(H\)-component from the unit component, we evaluate
\eqref{eq:flat} on \(\mathbf1\). Using \(u_i'=Y_i/A_\cf\) gives
\[
 A_\cf C_i(z,t)(H)=(z\theta_y+Y_i)C_i(z,t)(\mathbf1).
\]
Since \(\theta_y\mathcal W_i=Y_i\), the \(Y_i\) term cancels
the derivative of \(e^{-\mathcal W_i/z}\) in \eqref{eq:lr-stationary-unit}.
The computation of \eqref{eq:oscillatory-pf} gives
\(z\theta_y I_i[1]=I_i[-\rho/3]\). Thus the \(H\)-component is
the same constant multiple as in \eqref{eq:lr-stationary-unit} of
\[
 \Theta(z/a)\Theta(z/b)\,e^{-\mathcal W_i/z}
       I_i[-\rho/(3A_\cf)].
\]

We use the elementary symmetric coordinates of Brini and Schuler
from the construction cited at \eqref{eq:mirror-phase}. At the
critical point on \(Y_0\), let \(q=Y_0+(a+b)/3\) be the common
value of the \(q_j\). We choose local cube roots \(q_j^{1/3}\)
whose values there are a cube root of \(q\) times the three
distinct cube roots of unity. The Vandermonde determinant makes their elementary symmetric
functions \(\sigma_1,\sigma_2,\sigma_3\) local coordinates, with
\(\sigma_3=q\) at the critical point.
Since \((\rho/q)^3=y^{-1}\) and \(\rho/q=-3Y_0/q\to-3\), the
branch \(y^{-1/3}\) with limit \(-3\) gives \(\rho=y^{-1/3}\sigma_3\)
on this coordinate neighborhood. We set
\(\kappa=3+y^{-1/3}=-\xi+O(\xi^2)\) and \(r=\kappa\sigma_3\).

\begin{lemma}
\label{lem:conifold-saddle}
For \(ab(a+b)\ne0\), the critical point on the branch \(Y_0\) has
\((\sigma_1,\sigma_2,r)=(0,0,a+b)\). Up to an additive constant,
the phase is
\[
 \mathcal W=\sigma_1^3-3\sigma_1\sigma_2
             +r-(a+b)\log r+(a+b)\log\kappa .
\]
Its Hessian at the critical point is invertible. The measure
\(-\rho\,d\Omega/(3A_\cf)\) extends holomorphically to \(\kappa=0\)
near this point, with value a nonzero constant multiple of
\(d\sigma_1\wedge d\sigma_2\wedge dr/r\).
\end{lemma}
\begin{proof}
Since \(\sum_jq_j=\sigma_1^3-3\sigma_1\sigma_2+3\sigma_3\) and
\(\prod_j q_j=\sigma_3^3\), substituting \(\sigma_3=r/\kappa\)
into \eqref{eq:mirror-phase} gives the displayed phase.
On \(Y_0\) the critical equations in these coordinates give
\(\sigma_1=\sigma_2=0\) and \(r=a+b\). The Hessian is block
diagonal there, with transverse block
\(\left(\begin{smallmatrix}0&-3\\-3&0\end{smallmatrix}\right)\)
and radial entry \(1/(a+b)\).

Let \(\Disc\) be the discriminant of
\(u^3-\sigma_1u^2+\sigma_2u-\sigma_3\), and choose the square root
\[
 \sqrt{\Disc}=
 \det\!\left(
 \frac{\partial(\sigma_1,\sigma_2,\sigma_3)}
      {\partial(q_0^{1/3},q_1^{1/3},q_2^{1/3})}\right).
\]
In \eqref{eq:mirror-phase} the three logarithmic differentials
contribute \(3^3\) when written in the cube roots. The factor \(1/3\)
and the change to symmetric coordinates therefore give
\[
 d\Omega=9\,\frac{d\sigma_1\wedge d\sigma_2\wedge d\sigma_3}
                 {\sigma_3\sqrt{\Disc}}.
\]
At fixed \(y\), \(d\sigma_3/\sigma_3=dr/r\) and
\(\rho=r/(\kappa y^{1/3})\), so the inserted measure is
\[
 -\frac{\rho}{3A_\cf}d\Omega
 =-\frac{3\,d\sigma_1\wedge d\sigma_2\wedge dr}
 {A_\cf y^{1/3}\,(\kappa\sqrt{\Disc})}.
\]
The coefficient of \(\sigma_3^2\) in \(\Disc\) is \(-27\), and
the other terms have degree at most one in \(\sigma_3\).
Thus \(\kappa^2\Disc=-27r^2+O(\kappa)\), which is holomorphic and
nonzero near \((\sigma_1,\sigma_2,r,\kappa)=(0,0,a+b,0)\).
The chosen square root \(\kappa\sqrt{\Disc}\) extends there
and at \(\kappa=0\) is a nonzero constant times \(r\).
Since \(A_\cf\) and \(y^{1/3}\) are units there, the measure
extends with the claimed value.
\end{proof}

\begin{corollary}\label{lem:gamma-normalization}
For fixed weights with \(ab(a+b)\ne0\), the scalar \(U(z)\) of
\eqref{eq:normalization} is
\begin{equation}\label{eq:gamma-normalization}
 U(z)=\Theta(z/a)\Theta(z/b)\Theta(-z/(a+b)).
\end{equation}
\end{corollary}
\begin{proof}
Subtracting the critical value from the phase of
Lemma~\ref{lem:conifold-saddle} cancels \((a+b)\log\kappa\).
The resulting phase and inserted measure extend to \(\kappa=0\),
where the Hessian is invertible. Each stationary phase coefficient
uses finitely many derivatives and inverse Hessian factors, so its
limit is computed with the limiting phase and measure.

The change \(\sigma_2=\widetilde\sigma_2+\sigma_1^2/3\) has unit
Jacobian and makes the transverse phase
\(-3\sigma_1\widetilde\sigma_2\). The limiting measure is constant
in these two variables, so the transverse integral contributes
only its leading Gaussian factor. The radial phase
\(r-(a+b)\log r\) with measure \(dr/r\) gives the normalized factor
\(\Theta(-z/(a+b))\) by Lemma~\ref{lem:stationary-gamma}.

Together with \(\Theta(z/a)\Theta(z/b)\) in the stationary phase series
for the \(H\)-component, this gives \(C_0(z,0)(H)\) as a constant times
the product in \eqref{eq:gamma-normalization}. All three factors have constant
term \(1\), so the constant is \(v(H)=(a+b)\omega_*\ne0\)
by Lemma~\ref{lem:local-spectrum}. Dividing
\(C_0(z,0)(H)=U(z)v(H)\) from Proposition~\ref{prop:local}
by \(v(H)\) proves the formula.
\end{proof}

\section{Cotangent classes and automorphism weights after cutting}\label{app:graphs}

\subsection{Cotangent classes and factorials under the forgetful map}

The dilaton factors in \eqref{eq:conifold-graph-factors}, including
both terms of the color-\(0\) splitting \eqref{eq:shift}, have
cotangent degree at least two. By Lemma~\ref{lem:graph-dimension},
each nonzero graph term has a stable target after forgetting all
dilaton leaves. Thus the target stays stable when some leaves are kept.

\begin{lemma}\label{lem:translation-cotangent}
Let \(\pi:\Mbar_{g,n+k}\to\Mbar_{g,n}\) forget the last \(k\)
markings and stabilize, with \(2g-2+n>0\).
Write \(\psi_i^{\mathrm{src}}\) and \(\psi_i^{\mathrm{tgt}}\)
for the cotangent classes on the source and target, respectively.
If \(\beta\) is a monomial in the source cotangent classes of
the forgotten markings with exponent at least two at each of them,
then for all \(d_1,\ldots,d_n\ge0\) we have
\[
 \pi_*\left(\beta\prod_{i=1}^n(\psi_i^{\mathrm{src}})^{d_i}\right)
   =\pi_*(\beta)\prod_{i=1}^n(\psi_i^{\mathrm{tgt}})^{d_i}.
\]
\end{lemma}
\begin{proof}
The cotangent-class comparison for maps to a point
\cite[appendix~2]{CG} gives the simultaneous forgetful formula
\[
 \psi_i^{\mathrm{src}}-\pi^*\psi_i^{\mathrm{tgt}}
 =\sum_{\varnothing\ne S\subseteq\{n+1,\ldots,n+k\}}[D_{\{i\}\cup S}]
 \qquad (1\le i\le n).
\]
Here \(D_{\{i\}\cup S}\) parametrizes curves with a rational tail
whose markings are \(i\) and the forgotten markings in \(S\).
For its gluing map \(\iota_S\), the classes \(\iota_S^*\psi_j^{\mathrm{src}}\)
with \(j\in S\) come from the compactified tail factor
\(\Mbar_{0,|S|+2}\), with an additional marking at the node.
Their powers in \(\beta\) have total codimension at least
\(2|S|>|S|-1=\dim\Mbar_{0,|S|+2}\), so \(\iota_S^*\beta=0\).
The marking \(i\) distinguishes the tail, so \(\iota_S\) has
generic degree one onto the divisor. The projection formula gives
\(\beta[D_{\{i\}\cup S}]=(\iota_S)_*(\iota_S^*\beta)=0\).

Since the difference of two \(d_i\)-th powers for \(d_i>0\)
is divisible by the difference of their bases, we can replace each
\((\psi_i^{\mathrm{src}})^{d_i}\) by \(\pi^*(\psi_i^{\mathrm{tgt}})^{d_i}\)
in the product with \(\beta\). The projection formula for \(\pi\)
gives the identity.
\end{proof}

\begin{lemma}\label{lem:dilaton-labels}
In a graph sum weighted by reciprocal automorphism orders, the
\(k\) unlabelled dilaton leaves can be labelled using a fixed set
of \(k\) labels, with an additional factor \(1/k!\).
If \(m\) leaves carry one factor and \(k-m\) carry another, fixed
disjoint label sets for the two types give the factor
\(1/(m!(k-m)!)\). The graph factors are invariant under relabelling
within each type. In both cases the new automorphism groups
preserve the leaf labels, and any prescribed cut labels remain fixed.
\end{lemma}
\begin{proof}
The automorphism group of the original graph acts on the \(k!\)
labellings while fixing the prescribed cut flags. Its orbits are the
isomorphism classes of labelled graphs that yield the original graph
on erasing the leaf labels. The automorphism
group of a labelled graph is the stabilizer of its labelling.
Its reciprocal order is the orbit size divided by the original
group order. Summing over orbits and dividing by \(k!\) recovers
the unlabelled weight.

For a graph with two leaf types, the automorphism group preserves
the types. The same orbit count with \(m!(k-m)!\) labellings gives
the stated factor for fixed label sets. In the expansion of
\eqref{eq:shift}, permuting leaf labels and fixing the cut labels
identifies the graph sums for any two \(m\)-element sets of
\(q_t\)-labels. Thus fixing one such set gives the weight
\(\binom{k}{m}/k!=1/(m!(k-m)!)\).
\end{proof}

\subsection{Automorphism weights from contraction and gluing}

We fix the cuts and the corresponding indices from the expansions
\eqref{eq:edges00} and \eqref{eq:edges0r}.
Each connected color-\(0\) component of the cut graph contracts to a
vertex of \(\bar\Gamma\) with the genus of that component. The edges
of \(\bar\Gamma\) pair the flags of the cut edges and of the edges
whose two flags have nonzero color, using the flag convention of
\cite[Definition~1.1]{BM}. A flag is incident to the image of its
original vertex. The contracted graph records the vertex colors,
genera, and indices of the color-\(0\) cut flags.

The decoration \(D_v\) is the corresponding component at a
color-\(0\) vertex or the original vertex with its leaves at a
nonzero color. Each flag of \(\bar\Gamma\) at \(v\) labels its own
marking on \(D_v\). An automorphism of \(D_v\) preserves its internal
graph and factors and fixes every prescribed flag label.
Each dilaton leaf carries its original factor in this count.
Lemma~\ref{lem:dilaton-labels} counts the two types of leaves inside
each color-\(0\) decoration.

Let \([D]\) be the class of \(D=(D_v)_v\) under label-preserving
isomorphisms. Each \(\sigma\in\Aut(\bar\Gamma)\) preserves incidence,
edge pairings, colors, genera, and cut indices. It acts on the classes
by transporting \(D_v\) to \(\sigma(v)\) and relabelling each flag
\(h\) by \(\sigma(h)\). Gluing the labelled flags in the prescribed
pairs gives \(\bar\Gamma(D)\). An internal color-\(0\) edge carries
\(E_*\), and a glued edge with two color-\(0\) flags carries
\(E_{00}-E_*\).

Cutting and contracting recover \(\bar\Gamma\) and the decorations
up to relabelling the flags of the contracted graph. An isomorphism of
glued graphs preserves
colors, genera, factors, cut choices, and indices, so it descends to
\(\bar\Gamma\). Conversely, if \(\sigma\) carries
one decoration class to another, the corresponding isomorphisms of
decorations send each flag labelled \(h\) to the flag labelled
\(\sigma(h)\). They glue since \(\sigma\) preserves the flag pairs.
Thus the glued isomorphism classes correspond to decoration orbits.

For fixed \(D\), the descent homomorphism has image the stabilizer
of \([D]\) by the lifting argument. Its kernel is
\(\prod_v\Aut(D_v)\), since an element over the identity fixes every
flag and the label-preserving automorphisms of the decorations glue.
A loop gives two distinct flags at one vertex, and parallel edges
give distinct flag pairs. An exchange in \(\Aut(\bar\Gamma)\) lifts
exactly when it stabilizes the decoration class.

The weight of a decoration orbit is its size times the contracted
graph weight and the product of decoration weights. By the
orbit--stabilizer formula and the kernel and image calculation,
this product is
\begin{equation}\label{eq:glued-graph-weight}
 \frac{|\Aut(\bar\Gamma)|}
      {|\operatorname{Stab}_{\Aut(\bar\Gamma)}([D])|}
 \frac{1}{|\Aut(\bar\Gamma)|}
 \prod_v\frac{1}{|\Aut(D_v)|}
 =
 \frac{1}{|\Aut(\bar\Gamma(D))|}.
\end{equation}
The right-hand side is the weight of the graph with fixed cut
choices and indices used in the proof of Theorem~\ref{thm:gap}.

\section{Barnes coefficients and low-genus logarithms}
\label{app:vacuum}

\subsection{The Barnes coefficient at the special weights}

We compute the zero-time coefficient \(R_g\) of
\eqref{eq:time-coefficients} for \(g\ge2\) at the weights
\eqref{eq:special}. For \((m,n)=(1,N)\), the fractional Volterra
initial value is \(V(x;\varepsilon)=\log x\) at zero hierarchy times
\cite[Lemma~6.2]{FVH}. Comparing with
\(V(x;\varepsilon)=\log x+\sum_{k\ge1}\varepsilon^{2k}P_k(1,N)x^{-2k}\)
\cite[equation~(6.4)]{FVH} gives \(P_k(1,N)=0\) for \(k\ge1\).

Thus only the term \(-C_g(1,N)\) in \cite[equation~(1.23)]{FVH}
contributes, giving
\[
 R_g=-\frac{(2g-3)!}{(N(N+1))^g}C_g(1,N).
\]
The generating function \cite[equation~(1.21)]{FVH} gives
\[
 C_g(1,N)=[v^{2g}]
 \frac{N(N+1)v^2}{4\sinh(Nv/2)\sinh((N+1)v/2)}.
\]

In \eqref{eq:barnes-coefficient}, the change \(v=(a+b)u\)
gives \(au=-Nv\) and \(bu=(N+1)v\). The oddness of \(\sinh\)
contributes a minus sign, and extraction at degree \(2g-2\)
contributes the factor \((a+b)^{2g-2}\). Multiplying the kernel
by \(v^2\) shifts the extraction to degree \(2g\), so
\[
 \begin{aligned}
 \beta_{2g-2}(a,b)
 &=- (2g-3)!\,(a+b)^{2g-2}
       [v^{2g}]\frac{v^2}{4\sinh(Nv/2)\sinh((N+1)v/2)}\\
 &=-\frac{(2g-3)!\,(a+b)^{2g-2}}{N(N+1)}C_g(1,N).
 \end{aligned}
\]
Since \(ab=-N(N+1)(a+b)^2\), the two coefficients satisfy
\(\beta_{2g-2}(a,b)=(-ab)^{g-1}R_g\).
With \(T=t/\sqrt{-3}\), this gives
\begin{equation}\label{eq:barnes-special}
 (3ab)^{g-1}R_g\,t^{2-2g}
   =(-3)^{g-1}\beta_{2g-2}(a,b)t^{2-2g}
   =\beta_{2g-2}(a,b)T^{2-2g}.
\end{equation}

\subsection{Logarithmic terms in total genera zero and one}

We define the low-genus conifold potentials by integrating the
specialized third derivative in genus zero and the specialized first
derivatives in genus one. We choose branches of the logarithm on a punctured sector and its
image under \(T=t/\sqrt{-3}\), with \(O(1)\) denoting a holomorphic
germ at the origin in either coordinate.

In genus zero and degree \(d>0\), the map forgetting one marking
on stable maps to \(\PP^2\) is the universal curve, including when
no markings remain \cite[Corollary~4.6]{BM}. The virtual class pulls
back along this map by \cite[Theorem~6]{BehrendGW}. The twisting
classes in \eqref{eq:refined-localization} pull back as well, since
contracting degree-zero rational components preserves the cohomology
of the bundles pulled back from \(\PP^2\). The evaluation pullback
of \(H\) has degree \(d\) on the fibers, so the projection formula
gives a factor \(d\) for each primary insertion of \(H\).
Thus \((\mathcal Q\partial_{\mathcal Q})^3\GW_0\) is the
positive-degree part of the Yukawa coupling.

By Lemma~\ref{lem:conifold-derivative}, the conifold substitution sends
\(\mathcal Q\partial_{\mathcal Q}\) to \(\partial_t\). The classical
cubic contributes the constant \(\eta(H^2,H)=-1/(3ab)\).
By \eqref{eq:gram-pairing}, \(\eta(H,H)=0\), so only the
\(H^2\)-term of \eqref{eq:quantum-square} contributes to
\(\eta(H\star H,H)\). Thus
\[
 \partial_t^3\GW_0^\cf
 =\eta(H\star H,H)-\eta(H^2,H)
 =-\frac{X}{3ab A_\cf^3}+\frac1{3ab}
 =\frac{1}{3ab\,t}+O(1).
\]
Here \(X=t^{-1}+O(1)\) and \(A_\cf=-1+O(t)\) by
\eqref{eq:coordinate}, so we also have \(X/A_\cf=-t^{-1}+O(1)\).

Since \(\partial_t^3(t^2\log t)=2/t\), subtracting
\(t^2\log t/(6ab)\) leaves a potential with holomorphic third
derivative. It extends holomorphically, since on the sector it is a
holomorphic triple primitive plus a polynomial of degree at most two.
With \(t^2=-3T^2\), the constant \(\log t-\log T\) contributes
only a quadratic term. Hence
\[
 \GW_0^\cf=-\frac{T^2\log T}{2ab}+O(1).
\]

The derivatives of \(\mathscr F_{0,1}\) and \(\mathscr F_{1,0}\)
in \cite[Example~5.14]{BS} have respective constant coefficients
\(-1/12\) and \(-1/24\), since \(A=X=1\) and \(F=0\) at \(y=0\).
The potentials \(F^{(0,1)}\) and \(F^{(1,0)}\) here contain only
positive degrees, so their large-radius derivatives are
\[
 \begin{aligned}
  \mathcal Q\partial_{\mathcal Q}F^{(0,1)}
    &=-\frac{F}{2A}+\frac{X-2}{12A}+\frac1{12},\\
  \mathcal Q\partial_{\mathcal Q}F^{(1,0)}
    &=-\frac{X}{24A}+\frac1{24}.
 \end{aligned}
\]
The substitution \eqref{eq:conifold-substitution} fixes these constants.
It sends \(\mathcal Q\partial_{\mathcal Q}\) to \(\partial_t\) by
Lemma~\ref{lem:conifold-derivative}. Since \(F_\cf\) is holomorphic
and \(X/A_\cf=-t^{-1}+O(1)\) as above, the derivatives satisfy
\[
 \partial_t F_\cf^{(0,1)}=-\frac1{12t}+O(1),\qquad
 \partial_t F_\cf^{(1,0)}=\frac1{24t}+O(1).
\]

Integration gives the logarithmic terms below. The holomorphic
primitives of the regular parts, the integration constants, and
the constant \(\log t-\log T\) all contribute to the holomorphic terms.
\[
 F_\cf^{(0,1)}=-\frac1{12}\log T+O(1),\qquad
 F_\cf^{(1,0)}=\frac1{24}\log T+O(1).
\]
Thus \(\GW_1^\cf=F_\cf^{(0,1)}+\frac{(a+b)^2}{ab}F_\cf^{(1,0)}\)
has logarithmic term \(\frac{a^2+b^2}{24ab}\log T\).

\par\medskip
\noindent\textbf{Funding.}
This work was partially supported by the National Natural Science
Foundation of China [grant number 12571069].

\par\medskip
\noindent\textbf{Declaration of competing interest}\par\nobreak\smallskip
\noindent The author declares no competing interests.

\par\medskip
\noindent\textbf{Data availability}\par\nobreak\smallskip
\noindent Data sharing is not applicable to this article as no datasets
were generated or analysed.

\par\medskip
\noindent\textbf{Declaration of generative AI and AI-assisted technologies
in the manuscript preparation process}\par\nobreak\smallskip
\noindent The author used GPT-6 Astra and Codex (OpenAI) to assist with
drafting and revising the exposition, LaTeX formatting, and reviewing the
mathematical arguments and references. The author reviewed and edited
the manuscript and takes full responsibility for its content.

\end{document}